\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand\C{\mathbb C}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}

\theoremstyle{definition}

\allowdisplaybreaks

\usepackage{mathtools,microtype}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Var}{Var}

\newcommand{\arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\zd}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\title[Sharp super-resolution constants and optimal sampling]{Sharp super-resolution constants for every clustered Fourier Gram eigenvalue and unique E-optimal sampling up to angular half-bandwidth $\pi/4$}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp super-resolution constants for every clustered Fourier Gram eigenvalue and unique E-optimal sampling up to angular half-bandwidth \unichar{"03C0}/4},pdfkeywords={super-resolution, optimal sampling, Fourier Gram matrix, confluent Vandermonde matrix, spectral asymptotics, E-optimal design, orthogonal polynomials}}
\begin{document}
\begin{abstract}
For a cluster of $k$ Fourier columns, $k\ge2$, on $[-1,1]$, the design maximizing the least profiled Gram eigenvalue is unique and has $k$ support points including both endpoints whenever the angular half-bandwidth is at most $\pi/4$. This threshold is sharp. The result permits arbitrary gaps, nonzero multipliers, repeated frequencies and fitting lower derivatives as nuisance columns. At half-bandwidth $h$ the log efficiency loss of Chebyshev sampling is at most $9\log(1+\tan^4(h/2))/k^2$, with equality at three columns. At fixed positive half-bandwidth, the worst log loss multiplied by $k^2/h^4$ tends to $1/16$ as the order grows. A cubic correction depending only on the frequency variance recovers the leading gain without changing the weights. For every nonzero profiled eigenvalue we compute the leading coefficient, a uniform fourth-order remainder after the first correction and a convergent expansion with a common truncation bound.
\end{abstract}
\maketitle
\section{Information in a cluster}
How accurately can a fixed grid measure the weakest linear combination in a cluster? The answer must account for columns already fitted. For example, estimating two small frequency shifts in the presence of unknown amplitudes requires projecting both derivative columns off the two amplitude columns. The least informative combination can then lose another power of the squared gap. We compute the constant at every level of this spectral separation.

Let $\mu$ be a finite positive nonzero measure on $[-1,1]$. Write
\[
 \Phi_j(\mu)=\min_{\deg q<j}\int |t^j-q(t)|^2\,d\mu(t),\qquad
 D_m(\mu)=\prod_{j=0}^{m-1}\Phi_j(\mu).
\]
Take $q=0$ for $j=0$. These definitions apply to unnormalized and discrete measures. For a list $U$ of $b$ real frequencies, repetitions included, form the nuisance space in $L^2(\mu)$ spanned at each $u$ of multiplicity $m(u)$ by
\[
 f_{u,a}(t)=(it)^a e^{iut}/a!,\qquad 0\le a<m(u).
\]
Choose distinct $y_1,\ldots,y_s$ with $m(y_j)$ possibly zero. Project the columns $c_j f_{y_j,m(y_j)}$, $c_j\in\C\setminus\{0\}$, orthogonally off this space. Write $S$ for their Gram matrix, with eigenvalues $\lambda_0\ge\lambda_1\ge\cdots$. All frequencies belong to $[-h,h]$ after a common translation. Define
\begin{equation}\label{eq:nu}
 \nu=\sum_{j=1}^s |c_j|^2
  \prod_{\substack{u\in U\\u\ne y_j}}|y_j-u|^2\,\delta_{y_j},
 \qquad R_l=\frac{\Phi_{b+l}(\mu)\Phi_l(\nu)}{((b+l)!)^2}.
\end{equation}
Every occurrence in the product counts. The omission of factors at $u=y_j$ is essential. Derivatives are with respect to angular frequency, taken before coalescence.

\subsection{Sampling the weakest direction}
Let $k=b+s\ge2$. Write $\lambda_*$ for the supremum of $\lambda_{s-1}$ over probability laws on the interval and $\lambda_{\rm Ch}$ for its value on the $k$ Chebyshev extrema, with endpoint weights $1/(2(k-1))$ and interior weights $1/(k-1)$. For $0<h\le\pi/4$ we prove
\[
 \boxed{\displaystyle
   1\le\frac{\lambda_*}{\lambda_{\rm Ch}}
       \le \big(1+\tan^4(h/2)\big)^{9/k^2}.}
\]
The optimal law is unique with $k$ support points. For physical time half-width $H$ and frequencies in cycles per unit time with total span $B$, the sharp condition is $HB\le 1/4$, since $h=\pi HB$ after centering. This conversion uses jets normalized in the rescaled angular variable. The bandwidth cannot be enlarged, and three columns force the factor nine. Theorems~\ref{th:threshold} and \ref{th:price} give the finite results. Theorem~\ref{th:large} proves that the leading log loss at high order is $V(x)^2/(16k^4)$ with additive error $O(h^4 k^{-5/2})$, where $V(x)$ is the sum of centered squares of all $k$ frequencies. Moving the nodes by \eqref{eq:correctnodes} recovers this gain. Theorem~\ref{th:fourth} gives the fourth-order coefficient separately at each fixed $k$. These statements concern estimation of the linear coefficients with the specified norm. They do not require estimating unknown frequencies.

\subsection{The leading coefficient}
Here is the simplest instance. With no fitted columns, $s=d+1$ and $y_j=2\pi H \xi_j$, one obtains
\begin{equation}\label{eq:original}
 \lambda_d=\frac{(2\pi H)^{2d}\Phi_d(\mu)}
 {(d!)^2\displaystyle\sum_j |c_j|^{-2}\prod_{i\ne j}|\xi_j-\xi_i|^{-2}}
 (1+O(h^2)).
\end{equation}
Here $H$ is the physical time half-width and $\xi$ is in cycles per unit time. For unweighted sample sums use counting measure. For singular values take square roots. In particular, two unit columns on a probability aperture have least squared singular value asymptotic to half the squared angular gap times the time variance.

\subsection{The correction}
For a list $z$ write $V(z)=\sum(z_i-\bar z)^2$. Write $Z_m(\rho)$ for a list drawn with law
\[
 \frac{\Delta(z)^2}{m!D_m(\rho)}\prod_{i=1}^m d\rho(z_i),
 \qquad \Delta(z)=\prod_{i<j}(z_j-z_i).
\]
The empty draw is deterministic. Orthogonalization followed by determinant expansion gives the normalizer. For $m=b+l$ put
\[
 B_l=\frac{\E V(Z_m(\mu))\ \E V(U\cup Z_l(\nu))}{m^2-1}
 \quad(m\ge2),\qquad B_l=0\quad(m<2),
\]
where union concatenates lists. Thus $0\le B_l\le4h^2/3$.
\begin{thm}[Uniform spectral expansion]\label{th:spectrum}
For all sufficiently small $h$, the rank is $r=\min(s,(|\supp\mu|-b)_+)$, with the natural convention for infinite support. For $0\le l<r$,
\begin{equation}\label{eq:all}
 \frac{\lambda_l}{R_l}=1+B_l-B_{l+1}
      +\frac{R_l}{R_{l-1}}-\frac{R_{l+1}}{R_l}+O(h^4).
\end{equation}
Omit a quotient involving an index outside $[0,r-1]$. Both the threshold and the remainder constant are absolute. The data may vary with $h$.
\end{thm}
The two $B$ terms measure loss in successive determinants. The two quotients remove contributions from the neighboring eigenvalues. For example, with two unit columns a gap $g$ apart on a symmetric probability aperture, writing $m_j=\int t^j\,d\mu$, the least eigenvalue is $g^2m_2/2-g^4m_4/24+O(g^6m_2)$, directly from the cosine expansion for small $g$. Formula \eqref{eq:all} extends this calculation without selecting a smallest gap or fixing the order.

\subsection{Relation to prior results}
For a fixed univariate configuration, Barthelm\'e and Usevich \cite[Theorem 4.2]{BU} compute products of leading eigenvalue coefficients through Vandermonde and Wronskian determinants. In their Corollary 4.3, equation (25), the Wronskian ratio at degree $d$ for a symmetric Fourier law is $(2\pi)^{2d}\Phi_d(\mu)/(d!)^2$ by extracting the derivative factors from the moment Gram. For unit weights the last Vandermonde Gram ratio is $(\sum |P'(\xi_j)|^{-2})^{-1}$, $P(x)=\prod(x-\xi_j)$, by the monic interpolation constraint. Thus the fixed-design coefficient in \eqref{eq:original} already follows in that case. The principal-minor proof extends to Hermitian Grams by conjugation. Maximizing $\Phi_d$ is classical highest-coefficient $c$-optimal design in the sense of Elfving \cite{Elf}, since the last diagonal entry of the inverse information matrix is $1/\Phi_d$. Diab and Batenkov \cite[Theorems 3.1 and 5.3]{DB} relate multivariate spectral groups to polynomial ranks. Batenkov, Diederichs, Goldman and Yomdin \cite[Theorem 2.3]{BDGY} give two-sided singular-value powers for a single cluster with controlled internal separation. Batenkov and Diab \cite[Theorems 3.1--3.3]{BD} treat confluent Fourier matrices and generalized spikes. Their full confluent matrix includes lower jets among the unknown coordinates. Here these jets can instead be removed before computing the spectrum. Minimax node estimation \cite{BGY,FL} concerns a nonlinear inverse problem. Our constants concern the linearized or linear experiment with its specified coefficient norm.

The fixed-cluster calculation and aperture optimization come from \cite{old,cap}. The uniform least-value comparison was developed in \cite{dec}. We include its proof and extend the calculation to every profiled eigenvalue with a uniform fourth-order relative residual. The multivariate interpolation comparison in \cite{M} has constants depending on order and gives different information.

\section{Determinants at arbitrary multiplicity}
Let $F_m=\prod_{a=0}^{m-1}a!$. For $m$ real entries $x$, let $G_x$ denote the Gram matrix of the full successive jets. Write $\Delta_*(x)$ for the Vandermonde product with equal pairs omitted. For diagonal $T,X$ with entries $t,x$ and Haar unitary $Q$ of size $m$ put $H=\tr(TQXQ^*)$ and $I(t,x)=\E_Q e^{iH}$.
\begin{lem}[Orbital determinant]\label{lem:orbital}
With $A(x)=\E_{t=Z_m(\mu)}|I(t,x)|^2$,
\[
 \det G_x=D_m(\mu)\Delta_*(x)^2 A(x)/F_m^2 .
\]
When $D_m=0$ the determinant is zero. For $a_h=1-2h^2/3>0$,
\[
 a_h^2\le |I|^2\le1,\qquad
 |I|^2=1-\frac{V(t)V(x)}{m^2-1}+O(h^4)
\]
uniformly, with zero quotient at $m\le1$.
\end{lem}
\begin{proof}
The Harish-Chandra--Itzykson--Zuber integral \cite{IZ,Y} gives
$\det[e^{it_p x_q}]=i^{\binom m2}\Delta(t)\Delta(x) I/F_m$ by analytic continuation. Divide out each within-block Vandermonde and let the arguments coincide. Divided differences give precisely the normalized jets. Integrating the squared modulus against $\mu^m/m!$ proves the identity.

The mean of $H$ is $\bar t\sum x_i$. Each diagonal of $QXQ^*$ has variance $V(x)/(m(m+1))$ by the uniform simplex law of squared row moduli. Their sum is fixed, giving variance $V(t)V(x)/(m^2-1)$ for $H$. This is at most $4h^2(1-\bar t^2)/3$. Center the phase and use $\cos u\ge1-u^2/2$.

For the remainder we detail the dimension dependence. Center both diagonal matrices to obtain $T_0,X_0$. The fourth moment of $\tr(T_0 Q X_0 Q^*)$ is $O(h^4)$. Indeed, for $m\ge48$ the Haar conjugation average on the fourth tensor power is orthogonal projection onto permutation operators by Schur--Weyl duality \cite{CS}. Their Hilbert--Schmidt Gram matrix has entries $m^{\#\mathrm{cycles}(\sigma^{-1}\tau)}$. After division by $m^4$ its off-diagonal absolute row sum is at most $23/m$, so its inverse after normalization has row norm at most two. Pairing $T_0^{\otimes4}$ with a permutation gives a product of cycle traces. Fixed points give zero and at most two cycles remain otherwise, giving bound $16m^2$. For $X_0$ the bound is $16m^2 h^4$. The projection formula proves the assertion. Smaller dimensions follow from $|\tr(T_0 QX_0 Q^*)|\le4mh$. Expand $\E\cos(H-H')$ for independent copies to conclude.
\end{proof}

\begin{lem}[A quotient of minor sums]\label{lem:minors}
Let $e_l$ be the elementary symmetric functions of the eigenvalues, $e_0=1$. For $0\le l\le r$ with $D_b>0$,
\[
 e_l=\left(\prod_{j<l}R_j\right)
 \frac{1-B_l+O(h^4)}{1-B_0+O(h^4)} .
\]
The numerator and denominator are averages in $[a_h^2,1]$ for $a_h>0$.
\end{lem}
\begin{proof}
A principal minor on $J$ is the augmented Gram determinant divided by the nuisance determinant. The ratio of squared frequency Vandermondes, times the squared column multipliers, is
$\Delta(y_J)^2\prod_{j\in J}\nu\{y_j\}$. On summing over $|J|=l$ it contributes $D_l(\nu)$ and the discrete list law. The remaining scalar factor is $D_{b+l}(\mu)F_b^2/(D_b(\mu)F_{b+l}^2)$. Apply Lemma~\ref{lem:orbital} independently to time and frequency draws. For a finite support of size $M$, any prefix-closed sublist of $M$ jets is independent when $a_h>0$. If $b\ge M$ the nuisance columns already span. This proves the rank assertion as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:spectrum}]
Write $\rho_l=e_{l+1}/e_l$. Lemma~\ref{lem:minors} gives $\rho_l/R_l=1+B_l-B_{l+1}+O(h^4)$. Multiplying a monic trial polynomial by the variable yields $R_{l+1}/R_l\le h^2/(b+l+1)^2$. In particular $\rho_{j+1}/\rho_j\le q=2h^2$ for small $h$.

Locate a zero of $\sum_{j=0}^r e_j(-1/z)^j$ near $z=\rho_l$. Put $z=\rho_l w$ and divide by the term of index $l$. On $1/2\le w\le2$ this gives
\[
 1-w^{-1}-w\,\rho_l/\rho_{l-1}+w^{-2}\rho_{l+1}/\rho_l+O(q^3).
\]
Indeed a term $d$ positions left of $l$ or right of $l+1$ is bounded by $2^{d+1}q^{d(d+1)/2}$ for $d\ge2$. Missing terms vanish. The signs at the endpoints are opposite. The $r$ intervals are disjoint, so each contains one eigenvalue in descending order. First $w=1+O(q)$ and then $w=1+\rho_l/\rho_{l-1}-\rho_{l+1}/\rho_l+O(q^2)$. Substitution proves \eqref{eq:all}.
\end{proof}

\subsection{Computing the correction without subset sums}
Let $P$ be projection onto degrees below $m$ in $L^2(\rho)$ and let $L$ multiply by the coordinate. For $Z_m(\rho)$ the sum $Y$ of its entries satisfies
\[
 \E Y=\tr(PLP),\qquad \Var Y=\|(I-P)LP\|_{\rm HS}^2,\qquad
 \E\sum z_i^2=\tr(PL^2P).
\]
Indeed the generating function $\E\prod(1+uz_i)$ equals $\det(I+uPLP)$ on the polynomial space by determinant expansion. Comparing its first two coefficients and using the first identity also for $z_i^2$ proves the formulas. Thus one needs only a Jacobi matrix and one boundary recurrence coefficient. For the union with $U$, add its deterministic sums and sums of squares before centering. These operations avoid enumerating $\binom{s}{l}$ minors.

\section{A convergent expansion at every order}
The constants in a fixed-size perturbation series need not control growing clusters. Here a single disk works for all spectral indices, including the least one. We use normalized lists $X=U/h$ and $Y=y/h$ in $[-1,1]$ and freeze the masses of \eqref{eq:nu} at their given values. Write $\nu_*$ for the resulting measure at the normalized target locations and set
\[
 \alpha_j=\frac{\Phi_{b+j}(\mu)\Phi_j(\nu_*)}{((b+j)!)^2},
 \qquad R_j=h^{2j}\alpha_j .
\]
Freezing the masses defines an auxiliary continuation for each instance. It permits arbitrary relative masses, even if their ratios vary faster than any power of $h$.

\begin{lem}[Orbital Laplace estimate]\label{lem:laplace}
For any two real lists $t,x$ of length $m$ in $[-1,1]$, put
$H_0=\tr(TQXQ^*)-\bar t\sum_i x_i$ as in Lemma~\ref{lem:orbital}. For every real $u$,
\[
                              \E e^{uH_0}\le e^{u^2}.
\]
\end{lem}
\begin{proof}
For a skew-Hermitian matrix $A$ let $\partial_A$ denote left differentiation along $e^{vA}Q$ at $v=0$. Sum over an orthonormal real basis for the skew-Hermitian matrices in Hilbert--Schmidt norm. For $B=QXQ^*$,
\[
 \sum_A \partial_A^2H_0=-2m H_0,\qquad
 \sum_A|\partial_A H_0|^2=\|[B,T]\|_{\rm HS}^2\le4m .
\]
Indeed the basis $iE_{jj},(E_{jk}-E_{kj})/\sqrt2,i(E_{jk}+E_{kj})/\sqrt2$ for $j<k$ in the last two families gives $\sum A^2=-mI$, $\sum ABA=-\tr(B)I$. Expand the double commutator for the first formula and apply Parseval for the second. By invariance the integral of $\sum_A\partial_A(e^{uH_0}\partial_A H_0)$ vanishes. For $u\ge0$ this bounds the logarithmic derivative of the moment generating function by $2u$. Integrate and reverse $T$ for the other sign.
\end{proof}

For $0\le j\le r$ draw $t=Z_{b+j}(\mu)$ and the frequency list $X\cup Z_j(\nu_*)$ independently. Use these lists in the preceding lemma and take two conditionally independent Haar draws $H_0,H'_0$ on them. Define the entire functions
\[
 A_j(z)=\E\cos(\sqrt z(H_0-H'_0)).
\]
For empty lists use $A_0=1$. By the power series and the lemma,
\begin{equation}\label{eq:disk}
 |A_j(z)-1|\le \E\cosh(\sqrt{|z|}(H_0-H'_0))-1\le e^{2|z|}-1.
\end{equation}
Let $P_j=\prod_{i<j}\alpha_i$ with $P_0=1$. For $-l\le a\le r-l$ put $C_{l,a}=P_{l+a}/(P_l\alpha_l^a)$. Each lies in $(0,1]$ because $\alpha_{i+1}\le\alpha_i/(b+i+1)^2$. In particular $C_{l,0}=C_{l,1}=1$.

\begin{thm}[Uniform analytic expansion and local computation]\label{th:series}
For $0<h\le1/8$ and $0\le l<r$, one has $\lambda_l=R_l w_l(h^2)$, where $w_l(0)=1$ and $w_l$ is analytic on a neighborhood of $|z|\le1/64$. It is the unique solution in $|w-1|<1/2$ of
\begin{equation}\label{eq:root}
 \sum_{a=-l}^{r-l}(-1)^a w^{1-a}z^{a(a-1)/2} C_{l,a} A_{l+a}(z)=0 .
\end{equation}
The coefficient of $z^p$ needs only indices with $a(a-1)\le2p$. For $0<h<1/8$ the Taylor polynomial $w_l^{[p]}$ through degree $p$ satisfies
\[
 \left|\lambda_l/R_l-w_l^{[p]}(h^2)\right|
 \le\frac{(64h^2)^{p+1}}{2(1-64h^2)} .
\]
\end{thm}
\begin{proof}
Lemma~\ref{lem:minors} before Taylor expansion gives
$e_j=h^{j(j-1)}P_j A_j(h^2)/A_0(h^2)$. Substitute $\lambda=h^{2l}\alpha_l w$ in $\sum(-1)^j e_j/\lambda^j$ and remove the common factors to obtain \eqref{eq:root}. On $|w-1|=1/2$ the terms $a=0,1$ differ from $w-1$ by at most $(5/2)(e^{1/32}-1)$. The other terms have absolute sum bounded by
\[
 e^{1/32}\sum_{d\ge1}\big((3/2)^{d+1}+2^d\big)64^{-d(d+1)/2}<0.08.
\]
Thus Rouch\'e's theorem gives one simple root, analytic throughout the closed disk and slightly beyond. At real $h$ the resulting intervals for the eigenvalues are disjoint by the bound on consecutive $\alpha_i$, so the roots occur in the specified order. Apply Cauchy's estimate to $w_l-1$ and sum the tail. Since the equation at zero is $w-1=0$, at each positive power the new unknown coefficient enters with multiplier one. This proves the computation rule.
\end{proof}
In particular, putting $w=1$ at the first step of the recursion recovers all four correction terms of \eqref{eq:all}. A fixed coefficient can be evaluated by finite moments without numerical differentiation. Expand the even power of the Haar difference. Each conditional moment is a Haar tensor projection as in Lemma~\ref{lem:orbital}, with the permutation Gram pseudoinverse if the tensor degree exceeds the dimension. Products of cycle traces are symmetric polynomials in each list. For a list drawn from $Z_m(\rho)$, joint power-sum moments follow by differentiating
\[
 \E\exp\left(\sum_i\sum_{v=1}^{2p} s_v z_i^v\right)
 =\frac{\det[\int t^{a+b}\exp(\sum_{v=1}^{2p}s_v t^v)\,d\rho(t)]_{0\le a,b<m}}{D_m(\rho)} .
\]
This is the determinant integration formula again. Truncate at total degree $2p$. For fixed $p$ the operations are polynomial in the list sizes given the scalar moments. Conditioning of moment matrices is a separate numerical consideration.

\subsection{Evaluating the coefficients by bordered moment matrices}
The following alternative avoids both Haar integration and enumeration of subsets. It also treats fixed nuisance locations that coincide with random target locations. For length $m$ and increasing nonnegative integer indices $a=(a_1,\ldots,a_m)$ put
\[
  s_a(z)=\det[z_j^{a_i}]/\Delta(z),\quad
  n_a=\sum_i(a_i-i+1),\qquad b_a=\prod_i (i-1)!/a_i!.
\]
These symmetric polynomials are continued at repeated arguments. Expanding the exponential determinant by Cauchy--Binet in Lemma~\ref{lem:orbital} gives
\[
 I(t,\theta x)=\sum_a (i\theta)^{n_a} b_a s_a(t)s_a(x).
\]
To compute $[z^p]A_j$, multiply the series at $\theta$ and $-\theta$, retaining $n_a+n_c=2p$. Average the two factors $s_a s_c$ separately over the time and frequency lists. The phase of centering cancels. Only partitions of integers at most $2p$ occur.

We use the generalized Andr\'eief identity of Kieburg and Guhr \cite[Appendix C.1]{KG} after dividing out the fixed and cross differences. We include the determinant argument to specify the sign and normalization.
\begin{prop}[A bordered moment rule]\label{pr:border}
Let $x$ consist of a fixed list $X=(x_1,\ldots,x_b)$ followed by $Z_j(\rho)$, $m=b+j$. For $f_i(u)=u^{a_i}$ define columns and polynomial vectors
\[
 (C_a)_{il}=[x_1,\ldots,x_l]f_i,\qquad
 (g_a(u))_i=[x_1,\ldots,x_b,u]f_i .
\]
With $G_{ac}=\int g_a(u)g_c(u)^\top d\rho(u)$,
\[
 \E s_a(x)s_c(x)=
 \frac{(-1)^b}{D_j(\rho)}
 \det\begin{pmatrix}G_{ac}&C_a\\ C_c^\top&0\end{pmatrix}.
\]
Empty blocks are omitted. No inverse nuisance gaps occur.
\end{prop}
\begin{proof}
Newton elimination on the fixed columns, then on each variable column against just the fixed ones, divides the alternant by $\Delta(X)$ and the cross differences. Thus $s_a(x)$ is the determinant with columns $C_a,g_a(u_1),\ldots,g_a(u_j)$ divided by $\Delta(u)$. Polynomial continuation gives the assertion at coincidences in the fixed or cross differences. On multiplying two such expressions the remaining denominators cancel against the sampling density. Expand both determinants along their first $b$ columns and integrate the complementary minors by the determinant integration formula. Their factor $j!$ cancels that in the density. The resulting sum is the block determinant expanded along its last $b$ columns and rows, with sign $(-1)^b$ from the border.
\end{proof}
For the time list take $b=0$. A monomial of degree $a$ on a list of length $l$ has divided difference equal to the complete homogeneous polynomial of degree $a-l+1$ there, zero for negative degree, by expanding $\prod(1-z_i u)^{-1}$. Thus for fixed truncation degree the algorithm needs polynomially many scalar operations in $k$. For discrete laws it can use the sums defining $G_{ac}$ directly. Numerical cancellation in the determinants can still require increased precision.

\section{Uniform recovery of the spectral subspaces}
The same two polynomial measures describe the weak directions, including their phases. Put
\[
 d_j=c_j\prod_{u\in U,\ u\ne y_j}(y_j-u),\qquad
 \theta_m=\E\,\overline{Z_m(\mu)},
\]
where the bar on a real list denotes its arithmetic mean. For $1\le l\le r$ let $\mathcal L_l$ be the space of vectors
\[
       \big(\overline{d_j}\, e^{-i\theta_{b+l} y_j}p(y_j)\big)_{j=1}^s,
                 \qquad \deg p<l .
\]
\begin{thm}[Spectral subspaces with phase correction]\label{th:flag}
Let $P_l$ project onto the first $l$ eigenvectors of $S$ in descending order. Then
\[
           \|P_l-P_{\mathcal L_l}\|_{\rm HS}\le C h^2
\]
with an absolute constant for the same small-band regime. For symmetric sampling the phase vanishes, so the individual unit eigenvectors agree up to phase and $O(h^2)$ in norm with the weighted orthonormal polynomial vectors for $\nu$.
\end{thm}
\begin{proof}
Write $J$ for an increasing $l$-subset. Let $v_J$ be proportional to $\overline{\Delta(y_J)\prod_{j\in J} d_j}$ with a common positive normalizer making $\sum|v_J|^2=1$. Thus $|v_J|^2$ gives the subset law of $Z_l(\nu)$. Put $S_J=\sum_{j\in J}y_j$, $D_J=S_J-\E S_J$ under that law. We first record
\begin{equation}\label{eq:fourth}
                         \E D_J^4\le 16h^4 .
\end{equation}
In the orthonormal polynomial basis of $L^2(\nu)$ let $L$ be multiplication by the variable, tridiagonal with norm at most $h$. On the exterior power let $\mathcal A$ apply $L$ in one slot and sum over slots. In the atom basis it has eigenvalues $S_J$. The unit wedge $w$ of the first $l$ polynomials has squared atom coordinates $|v_J|^2$, by the evaluation determinant. In the polynomial basis $(\mathcal A-\E S_J)w$ is a multiple of the wedge replacing the last index $l-1$ by $l$, of modulus at most $h$, or zero at full size. On that new wedge the centered diagonal has magnitude at most $2h$ and at most three off-diagonal replacements survive, each of modulus at most $h$. The squared norm after two applications proves \eqref{eq:fourth}.

In the exterior matrix of $S$ a mixed minor on $J,K$ is the mixed Gram determinant on $U+J,U+K$ divided by the nuisance determinant, by block elimination. Polarize Lemma~\ref{lem:orbital}, keeping $U$ first and each target list in its column order. Up to a common positive scalar the exterior matrix is the mean over $t=Z_{b+l}(\mu)$ of $q(t)q(t)^*$, where
\[
 q_J(t)=v_J\overline{I(t,U+Y_J)} .
\]
Here $Y_J$ is the list of target locations. The signed cross differences with $U$ are the products in $d_j$, obtained by dividing out equal-pair differences before taking limits. Removing the phase common to all components, the variance estimate of Lemma~\ref{lem:orbital} and $|e^{iz}-1-iz|\le z^2/2$ for real $z$ give
\[
 q_J(t)=v_J\{1-i\bar t D_J+O(h^2+D_J^2)\}.
\]
The error vector has norm $O(h^2)$ by \eqref{eq:fourth} and the linear term has norm $O(h)$. Averaging the outer products therefore gives $v'v'^*+O(h^2)$ in operator norm, where $v'_J=v_J\exp(-i\theta_{b+l}D_J)$. This unit vector is the normalized wedge of $\mathcal L_l$ up to a common phase. Projection of the leading eigenvector equation off $v'$ bounds its sine angle by $O(h^2)$, since the top eigenvalue is at least $1-O(h^2)$. The leading eigenvector of the exterior matrix is the wedge of the top $l$ eigenvectors. Its squared overlap with $v'$ is the product of the squared cosines of the principal angles. Hence the sum of their squared sines is at most the negative logarithm of that product, of order $h^4$. Twice this sum is the squared Hilbert--Schmidt distance. In the symmetric case the approximating spaces nest, so subtract consecutive projectors.
\end{proof}

\section{A finite-band inequality and its sharpness}
Let $x$ list all $b+s=k$ frequencies with multiplicities $m_z$ including targets. Define
\[
 L=\frac{\Phi_{k-1}(\mu)}{((k-1)!)^2}
 \left(\sum_j |c_j|^{-2}\prod_{z\ne y_j}|y_j-z|^{-2m_z}\right)^{-1}.
\]
The product is over distinct locations. Interpolating a monic degree $s-1$ polynomial on the targets gives one linear constraint on its values with coefficients $1/\prod_{i\ne j}(y_j-y_i)$. Weighted least squares yields $L=R_{s-1}$.
\begin{thm}[Least information at finite bandwidth]\label{th:least}
For $0<h<\sqrt{3/2}$ one has $a_h^2 L\le\lambda_{s-1}\le a_h^{-2} L$. The limiting multiplier one is sharp uniformly over all data of full rank.
\end{thm}
\begin{proof}
Rank loss is covered by Lemma~\ref{lem:orbital}. Suppose $k>1$ and the rank is full. Take the block of the inverse full Gram matrix on the targets, which is $S^{-1}$. Before division by the determinant the cofactor matrix on this block is an integral of outer products of signed column-deletion minors on the same $k-1$ rows, by polarized determinant expansion. The common scalar in the outer product after integration against the normalized time list law is
\[
 C=D_{k-1}(\mu)\Delta_*(x)^2\prod_j|c_j|^2/F_{k-1}^2 .
\]
The vector has entries $v_j I(t,x\setminus y_j)$ up to conjugation, deleting one occurrence, with $|v_j|=|c_j|^{-1}\prod_{z\ne y_j}|y_j-z|^{-m_z}$. The phases of $v_j$ are fixed. Remove the \emph{same} phase $\exp(i\bar t\sum x_i)$ from every entry. Each random angle now has mean $-y_j\bar t$ and second moment at most $h^2\bar t^2+4h^2(1-\bar t^2)/3$. All dephased orbital integrals have real part at least $a_h$. Testing in the direction of $v$ gives the lower norm bound $C a_h^2\|v\|^2$ and the trace gives the upper bound $C\|v\|^2$. Lemma~\ref{lem:orbital} applied to the denominator proves the result. For $k=1$ there is equality.
\end{proof}
For example, with unknown complex amplitudes $a_j$ and complexified shifts, take $m_z=2$, $c_j=a_j$. For one unknown shift take multiplicity two there and one elsewhere. In physical frequency units multiply the derivative by $2\pi H$. Under real shifts the quadratic form is $\Re S$, so the lower bound persists. Equality of the real and complex spectra holds for reflection-symmetric sampling and common multiplier phase modulo signs, by conjugation and reflection. In general even two unit amplitude columns at $0,g$ have real minimum $g^2\int t^2d\mu/2+O(g^4)$ for probability sampling, in contrast to the variance in \eqref{eq:original}.

\section{Sampling before the cluster is known}
\begin{thm}[Optimal aperture and first correction]\label{th:design}
Fix $d=b+l$ and optimize $\lambda_l$ over probability designs on compact $E\subset[-1,1]$ containing at least $d+1$ points. The optimal leading factor in place of $\Phi_d$ is the squared monic minimax norm $\tau_d(E)^2$. On the interval, for $d\ge1$, put masses $1/(2d)$ at $\pm1$ and $1/d$ at the remaining $\cos(j\pi/d)$, $0<j<d$, and call this law $\mu_*$. Uniformly over the frequency data at fixed $d$,
\[
 \sup_\mu \lambda_l(\mu)=\lambda_l(\mu_*)\,(1+o(h^2)).
\]
Thus \eqref{eq:all} at $\mu_*$ computes even the first relative correction to the optimum.
\end{thm}
\begin{proof}
A monic minimax polynomial bounds the minimum from above. On $d+1$ successive alternating extrema take weights proportional to the absolute reciprocal nodal derivatives. Lagrange interpolation makes the minimax polynomial orthogonal to lower degrees, attaining the bound. At degree zero the leading factor is one, and on the interval with $b=l=0$ a point design attains the trace. For $d\ge1$ on the interval the monic polynomial is $2^{1-d}T_d$. Equality forces concentration on its extrema and orthogonality fixes the stated weights uniquely.

By compactness and upper semicontinuity of the infimum defining $\Phi_d$, any sequence attaining the supremum within relative $o(h^2)$ converges weakly to $\mu_*$ as $h\to0$. Indeed \eqref{eq:all} first forces convergence of $\Phi_d$ to its maximum. Near $\mu_*$ all time determinants through order $d+1$ are positive. The terms $B_l,B_{l+1}$ divided by $h^2$ vary equicontinuously there in the time moments since the scaled frequency spreads are bounded. The quotients divided by $h^2$ have the same property by \eqref{eq:nu}, since $\Phi_{i+1}(\nu)/\Phi_i(\nu)\le h^2$ and the time ratios are continuous there, including $\Phi_{d+1}/\Phi_d=0$ at $\mu_*$. Hence replacing the relative correction by its value at $\mu_*$ costs $o(h^2)$, while replacing the leading time factor can only increase it.
\end{proof}
For fixed nonzero gaps, the optimizer itself can move \cite{old}. A different question is how to guard against every order through $D+1$.
\begin{cor}[Unknown order]\label{cor:robust}
For $D\ge1$ let $u_D=(D+1)/(2D)$. The first-coordinate spectral measure of the zero-diagonal Jacobi matrix of size $D+1$ with successive off-diagonals $\sqrt{u_D},1/2,\ldots,1/2$ attains
\[
 \max_{\mu}\min_{1\le d\le D}4^{d-1}\Phi_d(\mu)=u_D
\]
on $[-1,1]$. Its least-eigenvalue competitive ratio against the best design for each full configuration of total order at most $D+1$ is at least $a_h^4u_D$ when $a_h>0$. No design guarantees more than $u_D$ over all such clusters. For all positive eigenvalue indices with $1\le b+l\le D$ the same limiting worst ratio holds, even with more targets, using zero achieved value at rank loss.
\end{cor}
\begin{proof}
Symmetrize by concavity. In the orthogonal polynomial basis the compressed multiplication matrix has zero diagonal and squared off-diagonals $\Phi_j/\Phi_{j-1}$. Pivots of $I-J$ for this contraction give $\Phi_j/\Phi_{j-1}=p_j(1-p_{j-1})$, $p_0=0$, $0<p_j<1$ before the last step, $p_D\le1$, provided all efficiencies are positive. Conversely these parameters give a contraction by the pivots and symmetry, and its first-coordinate law realizes the recurrence. Thus the efficiencies are $p_j\prod_{i<j}4p_i(1-p_i)$. Their optimal minimum satisfies $u_1=1$, $u_D=\max_p\min(p,4p(1-p)u_{D-1})=1-1/(4u_{D-1})$. The indicated recurrence coefficients equalize them. The criterion uses highest-coefficient efficiencies, denoted $D_1$ in \cite{DF}. In the unweighted problem of \cite[Theorem 3.2]{DF} take nominal degree one and include degrees one through $D$. The extra degree-one $D$-efficiency is $\sqrt{\Phi_1}$ and cannot lower the minimum since $\Phi_1\le1$. Compare also the canonical-moment approach to unknown degree in \cite{DS}. Apply Theorem~\ref{th:least} for the finite guarantee and shrink one distinct cluster at each order for the upper bound. Theorem~\ref{th:spectrum} gives the assertion for all indices with a universal relative $O(h^2)$ loss.
\end{proof}

\section{The unique optimizer at positive aperture}
The next theorem concerns the optimizer itself. For the harmonic trigonometric regression basis, Dette and Melas \cite{DM} treat partial circles, including the small-interval $E$-optimal problem \cite[Section 4.3.2]{Mel}. The choice of coefficient norm matters when changing between sine--cosine and complex columns. In real exponential regression, local $E$-optimal designs converge under coalescence to a weighted polynomial design. On the regular parameter domain the support and weights are analytic \cite[Theorems 3.1 and 3.4]{DMP}. In the Fourier setting the entire information matrix can lose rank at the collision. We remove that singularity before solving the stationary equations. The unprofiled fixed-frequency case was treated in \cite{old}. Here the common neighborhood works even as normalized gaps and relative weights degenerate.
\begin{thm}[Uniform saturation at fixed total order]\label{th:sat}
Fix $k=b+s\ge2$. There is $h_k>0$ such that every configuration above with $0<h<h_k$ has a unique probability design on $[-1,1]$ maximizing $\lambda_{s-1}$. Its support consists of the two endpoints and $k-2$ interior points. The design is symmetric. Under dilation of fixed normalized locations with fixed multipliers, the ordered support and weights are analytic in $h^2$ at zero, with the limits in Theorem~\ref{th:design} for $d=k-1$. The convergence to those limits is uniformly $O_k(h^2)$.
\end{thm}
\begin{proof}
Arrange the $k$ occurrences as $x_i=h z_i$ in blocks of equal location. Set $d=k-1$. Use the Newton columns
\[
 g_r(t)=[x_1,\ldots,x_{r+1}]\,e^{i(\cdot)t},\qquad 0\le r\le d .
\]
They are entire in the arguments, with value $(it)^r/r!$ at zero by the Taylor series. Let $K_\mu$ be their Gram matrix. In the original full scaled dictionary let $B$ be the change of columns to $g$, so $K_\mu=B^*G B$. Row $j$ of $B$ corresponding to a target is zero until its final occurrence is included. From that occurrence on its entry is
\[
 B_{jr}=c_j^{-1}\prod_{\substack{i\le r+1\\x_i\ne y_j}}(y_j-x_i)^{-1}.
\]
Indeed this is the coefficient of the highest normalized derivative in the residue formula for the divided difference. Thus with $v_j=B_{jd}$, the entire target row divided by $v_j$ has entries zero or $\prod_{i>r+1}(y_j-x_i)$. Let $D$ be the target rows divided by the single number $\|v\|$. By a diagonal unitary take $v_j/\|v\|$ to be nonnegative. For nonsingular designs
\[
 \|v\|^2\lambda_{s-1}=\lambda_{\max}(D K_\mu^{-1}D^*)^{-1}.
\]
Translations in carrier frequency preserve all the jets up to a common unitary.

Temporarily regard the normalized nonnegative unit vector as an independent parameter. For each of finitely many block patterns, allow even coincidences among the normalized locations in the polynomial formula for $D$, keeping the original zero pattern. These parameters lie in a compact set. At $h=0$ only the last column survives, of norm one. For designs near the Lobatto law, $K_\mu$ is invertible and the largest eigenvalue on the right is simple, bounded away from zero uniformly. Its reciprocal, denoted by $J$, extends real analytically in the locations, weights and $h$ on the saturated design chart with fixed endpoints. At zero it is $\Phi_d(\mu)/(d!)^2$ by projection. It is even in $h$: reversal conjugates $g_r$ with sign $(-1)^r$, and changes the column of $D$ by $(-1)^{d-r}$. All these assertions hold locally uniformly over the compact parameters.

The Hessian at the Lobatto design in the $k-2$ free positions and $k-1$ free weights is strictly negative. To see this, let $P$ be the monic Chebyshev polynomial. In the minimization of $\int(P+q)^2\,d\mu$ over lower-degree $q$, the Hessian with $q$ held zero is strictly negative on the interior position variables, zero on weights and mixed terms, since every interior extremum of $P^2$ on the support is a strict quadratic maximum. Minimizing in $q$ subtracts a positive semidefinite form by the Schur complement. On pure weight variations $a$ its kernel requires
$\sum a_i P(t_i)t_i^j=0$ for $j<d$. The Vandermonde nullspace gives a multiple of the original weights and $\sum a_i=0$ kills it. This proves strict negativity also for $d=1$.

The implicit function theorem gives a stationary design, positive and ordered, analytic in $h^2$, on a common small interval by compactness. For the physical dilation the independent vector used above can vary: its unnormalized entries have moduli $C_j h^{-(k-m_j)}$ with $m_j$ the total multiplicities. After extracting the largest inverse power the unit vector is analytic from the right in $h$. In fact $J$ depends on that parameter only through its squared entries. Use the simple nonzero eigenvalue of $K_\mu^{-1}D^*D$, whose coefficients use only those squares. They are analytic in $h^2$ after normalization. This proves the asserted analyticity and the uniform displacement estimate.

For global optimality differentiate $J$ at the stationary measure in the direction of adding a unit mass at $t$, writing the resulting sensitivity as $s_h(t)$. The inverse formula gives uniform $C^2[-1,1]$ convergence to $P(t)^2/(d!)^2$ by compactness and the derivative of the monic minimum. All support values equal $J$ by weight stationarity and homogeneity. Interior derivatives vanish by position stationarity. Hence $s_h(t)<J$ off the support: the interior contacts are strictly concave nearby, the endpoints have strict one-sided slopes, and the complement has a uniform gap. For the physical parameters $s_h$ is the squared modulus of the minimizing response times $\|v\|^2$, by differentiating the minimum over unit target vectors and free nuisance coefficients. Simplicity gives uniqueness up to phase. Testing this response against any other law bounds its objective by $\int s_h\,d\mu$, including singular designs. Equality forces the same support, since fewer points give zero. Distinct maximizing weights would give a segment of maximizers by concavity of the infimum of linear forms, contradicting the strict local Hessian. Reflection conjugates the unscaled Gram and the phases can be absorbed, so uniqueness gives symmetry.
\end{proof}

\section{The sharp universal sampling interval}

We determine the largest angular half-band on which every configuration has a unique saturated design. The argument starts with a finite-dimensional optimum. To certify it against all probability measures we control a divided difference at the design's \emph{own} nodes. This choice cancels the large interpolation products before any inequalities are used.

\begin{thm}[Sharp saturation threshold]\label{th:threshold}
Let $k=b+s\ge2$ and $0<h\le\pi/4$. For every configuration in \eqref{eq:nu}, the probability law on $[-1,1]$ maximizing the least eigenvalue of the profiled Gram is unique. It is symmetric, with $k$ positive masses at
\[
                     -1=t_0<t_1<\cdots<t_d=1,\qquad d=k-1 .
\]
Along a fixed dilation its nodes and weights are analytic in $h^2$ throughout this range and extend analytically to zero with the Chebyshev limit. For $k\ge3$ put $S_0=\sum_i|\prod_{j\ne i}(t_i-t_j)^{-1}|$. For every competing law $\rho$,
\begin{equation}\label{eq:global}
 1-\frac{\lambda_{s-1}(\rho)}{\lambda_*}\ge
 \frac{S_0^2}{20}\int(1-t^2)\prod_{i=1}^{d-1}(t-t_i)^2\,d\rho(t),
\end{equation}
where $\lambda_*$ is the optimum. For every $h>\pi/4$ there are two columns in the band for which the optimum is nonunique. Thus the universal threshold, including its endpoint, is $\pi/4$.
\end{thm}

We first prove the assertion for $k\ge3$. Center the full frequency list $x$ at its arithmetic mean. This removes a common carrier, leaving the absolute values of determinants and responses unchanged. In particular $\sum x_j=0$, the range is at most $2h$, and $|x_j|\le2hd/k$. In this section $t$ as a list denotes any symmetric grid with the indicated endpoints, and a hat deletes one entry. Write
\[
 D=I(t,x),\quad \phi_i(z)=I(t^{i\to z},x),\quad
 g_{ij}=I(t_{\widehat i},x_{\widehat j}),\quad
 p_i=\prod_{l\ne i}(t_i-t_l)^{-1}.
\]
Here $t^{i\to z}$ replaces $t_i$ by $z$, and $j$ in $g_{ij}$ indexes the occurrence belonging to a target. The scalar $D$ is real by symmetry.

\begin{lem}[A common sector for deleted determinants]\label{lem:sector}
Each $g_{ij}$ has positive real part and argument of absolute value at most $0.58$ radians. For real $z\in[-1,1]$,
\[
 \left|\frac{\phi_i(z)-D}{D(z-t_i)}\right|\le0.39,\qquad
 \left|\frac{d}{dz}\frac{\phi_i(z)-D}{D(z-t_i)}\right|\le0.095 .
\]
Use continuous values at the nodes.
\end{lem}
\begin{proof}
The maximum centered sum of squares of $m$ points on $[-1,1]$ is $b_m=m-(m\bmod 2)/m$, by convexity and evaluation at the corners. The variance in Lemma~\ref{lem:orbital} gives
\[
 \Re\phi_i(z)\ge D_0=1-\frac{h^2 b_k^2}{2(k^2-1)}.
\]
If $B=(Q\diag(x)Q^*)_{ii}$, then $\E B=0$ and $\E B^2\le v=h^2 b_k/(k(k+1))$. Differentiate under the integral. Cauchy--Schwarz after subtracting the mean of the exponential gives $|\phi_i'|\le\sqrt{v(1-D_0^2)}$ and $|\phi_i''|\le v$. Integration on the segment proves the two estimates with constants $\sqrt{v(1-D_0^2)}/D_0$ and $v/(2D_0)$. For $k=3$ use $b_3=8/3$. For $k\ge4$ use $k^2/(k^2-1)\le16/15$ and $v\le h^2/5$.

In $g_{ij}$ the mean angle has magnitude at most $2h/k$. At $k=3$ the centered two-by-two integral is real positive by reflection and the variance estimate. For $k\ge4$ center the deleted frequency list. The deleted time list is a union of opposite pairs, possible zeros and at most one unpaired entry $u=-t_i$. If there is no unpaired entry the centered integral is real positive. Otherwise condition on the Haar row at $u$. Write $B_1$ for the diagonal value of the centered frequency matrix in this row. The remaining compression has spectral range at most $2h$ by the variational principle, and the remaining time list is symmetric. The conditional integral over the other rows is real and lies in $[1-2h^2/3,1]$ by Lemma~\ref{lem:orbital}, since their sum of times is zero. Denote it by $W$. Then $\E B_1=0$, $\E B_1^2\le h^2/k$ and $|B_1|\le2h$. Subtracting the midpoint of the range of $W$ in the linear term yields
\[
 |\E W\sin(uB_1)|\le \frac{h^3}{3\sqrt k}+\frac{h^3}{3k}.
\]
The centered real part is at least $1-9h^2/16$ since $d\ge3$. The total argument is thus at most
\[
 \frac{2h}{k}+\arctan\frac{h^3(1/\sqrt k+1/k)}{3(1-9h^2/16)}
 <0.58 .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:threshold}]
Maximize the criterion over symmetric $k$-point grids with endpoints and symmetric weights, allowing zero weights and coincidences for compactness. The criterion is upper semicontinuous as an infimum of integrated squared responses with unit target vector and free nuisance coefficients. A full grid gives positive information and every degeneration gives zero by the rank calculation. We therefore have positive weights and distinct nodes.

\emph{Signs at the nodes.}
Let $A$ be the full square evaluation matrix, ordered with nuisance columns first. By the confluent determinant formula the target rows of $A^{-1}$ have entries
\begin{equation}\label{eq:invgrid}
                        d!\,v_j p_i g_{ij}/D ,
\end{equation}
where fixed row phases can be absorbed by a diagonal unitary and $v_j=|c_j|^{-1}\prod_{z\ne y_j}|y_j-z|^{-m_z}$ as in Theorem~\ref{th:least}. Indeed the highest derivative at a target is the final occurrence, so its cofactor leaves the complete lower jet. The time Vandermonde ratio with its sign is $p_i$. The target block of $A^{-1}\diag(1/w_i)A^{-*}$ is $S^{-1}$. It is real after removal of row phases by the conjugate pairing of opposite nodes. Each entry is positive by Lemma~\ref{lem:sector} since $2(0.58)<\pi/2$. Its top eigenvector $q$ can be chosen strictly positive and its top eigenvalue is simple.

Let $f$ be the minimizing response divided by $\sqrt{\lambda_*}$, where for the moment $\lambda_*$ denotes the grid value. The normal equations give the vector of its values as a positive multiple of $\diag(1/w_i)$ times the adjoint of the target rows in \eqref{eq:invgrid} applied to $q$. In particular its modulus is even. Differentiating the minimum with respect to the weights gives $\lambda_* |f(t_i)|^2$ and with respect to position gives $\lambda_* w_i (|f|^2)'(t_i)$. This follows by holding the minimizing coefficients fixed since the eigenvalue is simple and the nuisance fit unique. Stationarity in the symmetric chart therefore gives unit moduli at all nodes and zero derivatives at all interior nodes, including zero by symmetry. With a common choice of phase,
\[
   f(t_i)=\mathrm{sign}(p_i)\xi_i,\qquad
   |\xi_i|=1,\qquad |\arg\xi_i|\le0.58,\qquad
   \xi_{d-i}=\overline{\xi_i}.
\]

\emph{The interpolation remainder.}
Put $P(z)=\prod_i(z-t_i)$, $\pi'_i=|p_i|/S_0$, $a_i=\pi'_i\xi_i$. Replacing row $i$ in the evaluation determinant gives
\[
 \frac{f(z)}{S_0 P(z)}=R(z)+B(z),\qquad
 R(z)=\sum_i\frac{a_i}{z-t_i},\qquad
 B(z)=\sum_i a_i\frac{\phi_i(z)-D}{D(z-t_i)} .
\]
The last function is entire, $|B|\le0.39$, $|B'|\le0.095$ on the interval and $B(-z)=-\overline{B(z)}$ there by reflection. Define $G=ff^\#$ with $f^\#(z)=\overline{f(\bar z)}$. For a real argument $s'$ let $K(s')$ be the order-$2d$ divided difference of $G/S_0^2$ at the endpoints once, the interior nodes twice and $s'$ once. Its contour denominator is $P(z)^2(z-s')/(z^2-1)$. Consequently, writing $s'$ as $u$,
\begin{align}
 K(u)={}&\left|\sum_i a_i\right|^2+(u^2-1)|B(u)|^2\notag\\
 &+2\Re\sum_i\bar a_i
 \left((u+t_i)B(u)+(t_i^2-1)\frac{B(u)-B(t_i)}{u-t_i}\right).\label{eq:cancel}
\end{align}
Indeed the rational product $RR^\#$ contributes its coefficient at infinity after multiplication by $(z^2-1)/(z-u)$. The entire product contributes its value times $u^2-1$. Each mixed term is a first divided difference of $(z^2-1)B(z)$. Continuity covers repeated arguments.

Put $m=\sum_i\pi'_i|t_i|$. The sum of the $a_i$ is real and at least $\cos(0.58)$, while $\sum_i t_i a_i$ is imaginary of magnitude at most $m\sin(0.58)$. Use $|\Re B(u)|\le0.095|u|$ and $\sum_i\pi'_i t_i^2\ge m^2$. It follows that
\[
 K(u)\ge \cos^2(0.58)-0.19(2-m^2)-0.78m\sin(0.58)>1/20 .
\]
Here $0.39^2<0.19$ and the quadratic lower bound is smallest at $m=1$. By the contact conditions, Hermite interpolation of $G$ at the first $2d$ arguments gives the constant one. Hence
\begin{equation}\label{eq:remainder}
 1-|f(u)|^2=S_0^2 K(u)(1-u^2)\prod_{i=1}^{d-1}(u-t_i)^2 .
\end{equation}
Testing the minimizing response on any probability law proves global optimality and \eqref{eq:global}. All interior contacts are strict quadratic maxima, and the endpoint slopes are strict.

\emph{Uniqueness and continuation.}
Any other optimum must use the same contacts and the same minimizing response. If $\beta$ denotes the target coefficients in $f$, then
$A^*\diag(w)f_t=\lambda_*(0,\beta)^\top$ in nuisance and target blocks. Invertibility and the unit moduli force the weights. To prove analyticity at each positive bandwidth, use the saturated chart of Theorem~\ref{th:sat}. With the minimizing coefficients fixed, the second variation is strictly negative on interior position changes and vanishes on weight and mixed terms. Minimization in the coefficients subtracts a positive semidefinite form. The coefficient Hessian is positive definite after fixing phase, by the positive nuisance Gram and simplicity of the least profiled eigenvalue. A pure weight change $a$ of sum zero in the kernel of the subtracted form would have $A^*\diag(a)f_t$ normal to the coefficient constraint, hence a real multiple of $(0,\beta)^\top$. Pairing with the minimizing coefficients gives zero, forcing $a=0$. The chart Hessian is thus negative definite. The analytic implicit function theorem applies, and compactness, uniqueness and testing the previous full-rank design imply continuity of the maximizer. Theorem~\ref{th:sat} joins this branch to zero.

\emph{Two columns and the endpoint.}
For two distinct frequencies at distance $g\le\pi/2$ the criterion is maximized by minimizing $|\int e^{igt}\,d\mu|$. For two targets this follows from the two-by-two eigenvalue formula, and for one target from projection. The minimum is $\cos g$ by taking real parts, with equality only for equal endpoint masses. For a repeated frequency the profiled criterion is a positive multiple of the time variance, with the same unique optimum. Finally, for $h>\pi/4$ the two pure frequencies $-h,h$ admit equal masses on any two points at distance $\pi/(2h)$, all giving zero correlation.
\end{proof}

\begin{cor}[Small-band contact loss]\label{th:universal}
For $0<h\le1/100$ and $k\ge2$, put $J(u)=4^{d-1}(1-u^2)\prod_{i=1}^{d-1}(u-t_i)^2$. Then
\[
     1-\lambda_{s-1}(\rho)/\lambda_*\ge (1-20h^2)\int J\,d\rho .
\]
The relative directional loss at the optimum toward $\rho$ lies between $(1\pm20h^2)\int J\,d\rho$.
\end{cor}
\begin{proof}
The bounds of Lemma~\ref{lem:sector} give $|\arg \xi_i|\le h$, $|B|\le2h^2$ and $|B'|\le h^2$ in \eqref{eq:cancel} throughout this range. For $k=2$ the deleted integral is a single phase of magnitude at most $h$ in argument, and the same derivative estimates hold by the variance calculation. The positive inverse argument therefore applies here too. Formula \eqref{eq:cancel} gives $|K-1|\le10h^2$. Moreover
\[
  4^{d-1}\le S_0^2\le\sum p_i^2/w_i\le4^{d-1}a_h^{-4}.
\]
The first inequality follows by interpolating the Chebyshev polynomial. The last sum is $1/\Phi_d$ at the optimal grid by the monic constraint. Compare the upper estimate of Theorem~\ref{th:least} there with its lower estimate at the Chebyshev law. The claims follow from \eqref{eq:remainder}, since the directional derivative is obtained by testing the minimizing response.
\end{proof}

\section{The sharp price of using the Chebyshev grid}

Let $T_i=\cos(i\pi/d)$, $0\le i\le d$, with endpoint weights $1/(2d)$ and interior weights $1/d$, denoted by $\pi_i$. Reversing their order makes no difference. Let $\lambda_{\rm Ch}$ be the least profiled eigenvalue for this design. Neither the locations of the frequencies nor the multipliers are needed to implement it.

\begin{thm}[Sharp uniform efficiency]\label{th:price}
For all the models in \eqref{eq:nu}, $k=b+s\ge2$ and $0<h\le\pi/4$,
\begin{equation}\label{eq:sharpprice}
  0\le \log\frac{\lambda_*}{\lambda_{\rm Ch}}
  \le\frac9{k^2}\log\big(1+\tan^4(h/2)\big).
\end{equation}
For each $h$ equality in the upper bound occurs at three columns. On any band $0<h\le H\le\pi/4$, the best constants multiplying $h^4/k^2$ and $h^4/k$ are respectively
\[
 \frac{9\log(1+\tan^4(H/2))}{H^4},\qquad
 \frac{3\log(1+\tan^4(H/2))}{H^4}.
\]
The power $k^{-2}$ cannot be improved even at a fixed positive bandwidth.
\end{thm}

In the smaller range $H=1/100$ the best multiplier of $h^4/k$ is approximately $0.18750625$. At $H=\pi/4$ the best multiplier of $h^4/k^2$ is approximately $0.68622269$. The last assertion follows from Theorem~\ref{th:large} below. We first prove the finite inequality. Keep the centering and notation of Theorem~\ref{th:threshold} on the grid $T$. Write $W_0=2^{d-1}$, so $|p_i|=W_0\pi_i$ by the elementary Lobatto interpolation formula. One can also obtain these weights by differentiating $(z^2-1)U_{d-1}(z)$ at the nodes, where $U_{d-1}(\cos\theta)=\sin(d\theta)/\sin\theta$.

\subsection{Three columns}
At $k=2$ the loss is zero. At $k=3$ take the positive inverse eigenvector $q$ of the Chebyshev design as in \eqref{eq:invgrid}. Put $\rho_j=q_jv_j/\sum_l q_lv_l$ and $g_i=\sum_j\rho_j g_{ij}$. For the deleted pair of frequencies let $\delta_j$ be half their distance and $\mu_j$ their mean in centered coordinates. The cofactor at zero and the modulus at either endpoint are
\[
 c_0=\sum_j\rho_j\sinc(2\delta_j),\qquad
 c_1=\left|\sum_j\rho_j e^{i\mu_j}\sinc(\delta_j)\right|,
 \qquad \sinc u=\sin(u)/u,\quad \sinc 0=1 .
\]
Since $|\mu_j|\le 2h/3$ and $\delta_j\le h$, taking real parts and using the double-angle formula gives
$\cos h\le c_1/c_0\le1/\cos h$. The optimal grid is the same by Theorem~\ref{th:threshold}. Test its inverse on $q$. Minimizing the scalar quadratic form in the weights gives a lower bound proportional to $(\sum\pi_i|g_i|)^2$ by Cauchy--Schwarz. At the Chebyshev weights the corresponding value is proportional to $\sum\pi_i|g_i|^2$ with the same factor. Hence
\[
 \frac{\lambda_*}{\lambda_{\rm Ch}}\le
 \frac{2(c_0^2+c_1^2)}{(c_0+c_1)^2}\le 1+\tan^4(h/2).
\]
One target at zero and nuisance columns at $\pm h$ give equality. In this case there is only one inverse direction and $c_1/c_0=1/\cos h$.

\subsection{Separating interpolation and weight errors}
Suppose $k\ge4$. Define $q,\rho,g_i$ as above. Averages and variances in the grid index use $\pi$, with complex variance $\E|Z-\E Z|^2$. Put
\[
 a=\sum_j\rho_j\mu_j,\qquad \mu_j=-x_j/d,\qquad
 G_i=e^{iaT_i}g_i,\quad V=\sum_j x_j^2,\quad n=\frac V{k(k+1)}+a^2 .
\]
In particular $\E G_i$ is real. Write $b_r=r-(r\bmod2)/r$, $M=\sum_i T_i^2=(k+1)/2$ and $D=I(T,x)\ge 1-V/(4d)$.

\begin{lem}[A demodulated dual response]\label{lem:dual}
With the preceding notation,
\begin{equation}\label{eq:splitprice}
 \log\frac{\lambda_*}{\lambda_{\rm Ch}}\le
 \frac{\Var G_i}{(\E G_i)^2}
 +\left(\frac{n}{2(D+\sqrt{D^2-n})}\right)^2 .
\end{equation}
\end{lem}
\begin{proof}
Interpolate $\mathrm{sign}(p_i)e^{iaT_i}$ in the full exponential dictionary, writing $f$ for the result. Its target coefficient norm is at least
$d! W_0(\sum q_jv_j)|\E G_i|/D$ by testing on $q$ in \eqref{eq:invgrid}. The reciprocal Chebyshev eigenvalue is the square of the same prefactor times $\E |G_i|^2$. Testing $f$ on any law thus costs at most the ratio $\E |G_i|^2/(\E G_i)^2$ times $\|f\|_\infty^2$.

For $u=\cos\theta$, interpolation gives
\begin{align*}
 e^{-iau}f(u)&=\cos(d\theta)-\sin\theta\sin(d\theta) B(u),\\
 B(u)&=\sum_i\pi_i\frac{e^{-ia(u-T_i)}\phi_i(u)-D}{D(u-T_i)} .
\end{align*}
Here $W_0P(u)=-\sin\theta\sin(d\theta)$. The second moment of $B_i-a$, where $B_i=(Q\diag(x)Q^*)_{ii}$, is $n$. Thus $|B|\le\sqrt n/D$, $|B'|\le n/(2D)$ by differentiating the exponential and integrating the divided difference. Reflection gives $\Re B(0)=0$. Also $n<D^2$ since $n\le h^2(1/(k+1)+4/k^2)$ and $D\ge1-h^2 k/(4d)$. The squared modulus is bounded by the largest eigenvalue of the real two-by-two matrix with diagonal $1,(1-u^2)|B|^2$ and off-diagonal $-\sqrt{1-u^2}\Re B$. Its excess over one is at most
\[
 \frac{n^2}{4D^2}\frac{u^2(1-u^2)}{1-(1-u^2)n/D^2}.
\]
The maximum of the fraction is $(1+\sqrt{1-n/D^2})^{-2}$ by differentiation. Taking logarithms proves the result. Positivity of $\E G_i$ also follows from the next lemma.
\end{proof}

\subsection{A variance estimate for the deleted determinants}
The following bounds retain the dependence on order. They will also explain the limiting sharp constant. Put $m=k-2$, $z_i=T_i^2$, and
\[
 c=\frac{b_d}{d^2-1},\qquad e=\frac{b_m}{2(m^2-1)},\qquad
 e'=\min\left(e,\frac{8}{m(m+1)}\right),\qquad
 F=\begin{cases}2/d^2&k=4,\\5/d^2&k\ge5.\end{cases}
\]
For real $z\in[0,1]$ write
\begin{align*}
 L&=1-\tfrac12 h^2\{c(M-1)+1/(2d)\},\\
 R&=\frac{b_d}{d(d-1)\sqrt{32}}+
   \frac{h^2}{4}\max_{0\le z\le1} z\{e(M-2z)/d+z F/12\},\\
 I_0^2&=\frac{h^2}{d}\E_\pi\left[z_i
       \left(e'(M-2z_i)/2+z_i\sqrt F/6\right)^2\right] .
\end{align*}
\begin{lem}[Cofactor dispersion]\label{lem:disp}
We have $\E G_i\ge L>0$ and $\Var G_i\le h^4(R^2+I_0^2)$.
\end{lem}
\begin{proof}
\emph{One unpaired row.}
First draw a target $j$ with probabilities $\rho_j$ and form a Haar conjugate of the $d$ frequencies left after deletion. Denote one diagonal entry by $Y$ and set $C=Y-a$. Then
\begin{equation}\label{eq:row4}
 \E C=0,\qquad w=\E C^2=\frac{V}{dk}-a^2\le h^2/d,\qquad
 \E C^4\le F h^4 .
\end{equation}
Indeed the squared moduli in a row are uniform on the simplex. The generating series of their monomial moments gives
\[
 \sum_{l\ge0}\binom{d+l-1}{l}\E C^l u^l
 =\frac{1-u\sum_j\rho_j(x_j-a)}{\prod_{l=1}^k(1-u(x_l-a))}.
\]
This follows by expanding the geometric factors for each deletion, since the simplex integral of a monomial with powers $n_i$ and total $l$ is $\prod n_i!/(d(d+1)\cdots(d+l-1))$. The numerator uses $v=\sum_l(x_l-a)=-ka$. Expanding the logarithm shows that $S=\sum_l(x_l-a)^2-v^2=V-dka^2$ gives the variance and
\[
 \E C^4=\frac{3 S^2+6(\sum_l(x_l-a)^4-v^4)}{dk(k+1)(k+2)} .
\]
As $|x_l-a|\le2h$, the difference of fourth powers is at most $4h^2 S+4h^4$. Substitution gives the asserted bound with $5/d^2$. For $k=4$ maximize the convex fourth moment in the original frequencies, with deletion probabilities fixed. Centering $Y$ is linear in those frequencies for each realization. It suffices to take the corners $\pm h$. By reflection suppose $r=1$ or $2$ of the four are positive, the constant case being trivial. If $p$ is the probability of deleting a positive entry, the fraction of the simplex mass on surviving positive entries has moments of order $l\ge1$ equal to
\[
 \frac{p(r-1)^{\overline l}+(1-p)r^{\overline l}}{3^{\overline l}},
 \qquad u^{\overline l}=u(u+1)\cdots(u+l-1).
\]

Writing $t=p-1/2$, the fourth central moments after multiplying by $16$ are respectively
\[
 \frac5{27}+\frac{4t}{135}-16t^2\left(\frac{t^2+t}{27}+\frac1{45}\right),
 \qquad \frac15-\frac{8t^2}{45}-\frac{16t^4}{27}.
\]
Both are below $2/9$, proving \eqref{eq:row4}.

For $T_i\ne0$ put the chosen Haar row at time $-T_i$. Conditional on this row the other times are symmetric with squared sum $M-2z_i$. The conditional orbital integral $W_i$ of the remaining compression is real, and
\begin{equation}\label{eq:cond}
 G_i=\E W_i e^{-iT_i C},\quad
 1-h^2 e(M-2z_i)\le W_i\le1,\quad
 \mathrm{range}(W_i)\le h^2 e'(M-2z_i).
\end{equation}
The lower bound follows from the orbital variance. For the range estimate use the identity
\begin{equation}\label{eq:ibp}
 \partial_{u_l} I(u,y)-i\bar y I(u,y)
 =-\frac1r\sum_{j\ne l}(u_l-u_j)\E |B_{lj}|^2 e^{iH},
 \quad B=Q\diag(y)Q^*,\quad H=\sum u_jB_{jj}
\end{equation}
for length $r$. Indeed apply the integration by parts of Lemma~\ref{lem:laplace} to $B_{ll}-\bar y$ and $e^{iH}$. The gradient pairing of $B_{ll}$ and $H$ is $2\sum_{j\ne l}(u_l-u_j)|B_{lj}|^2$ by the commutator formula. The second moment of each off-diagonal entry is $V(y)/(r^2-1)$, by subtracting the diagonal contribution from the squared Hilbert--Schmidt norm. Applying \eqref{eq:ibp} in the frequency arguments, with the remaining times as $y$, gives a coordinate derivative bound $2h(M-2z_i)/(m(m+1))$. The ordered frequencies of any of these codimension-two compressions lie between $x_l$ and $x_{l+2}$ after sorting the full list by interlacing. Thus two such lists have $\ell_1$ distance at most $4h$. This proves the other range estimate, including variation in the deleted target.

\emph{Real variation.}
Write $U_i=\E W_i$ for the averaged integral after replacing the unpaired time by zero. If $T_i=0$, take $U_i=G_i$, which is real. The list for $U_i$ is symmetric of length $d$, with squared sum $M-2z_i$. Put
\[
       c_*=\sum_j\rho_j\, V(x_{\widehat j})/(d^2-1)\le h^2 c .
\]
For $z_i>z_l$ we claim
\begin{equation}\label{eq:pairder}
                  0\le (U_i-U_l)/(z_i-z_l)\le c_* .
\end{equation}
The lists are identical except for one opposite pair. For $U_i$ this pair is $\pm |T_l|$ and for $U_l$ it is $\pm|T_i|$, allowing a pair of zeros. Condition on the two Haar rows there. The remaining symmetric integral is in $[0,1]$ by Lemma~\ref{lem:orbital}. Interchanging the rows replaces the pair factor by $\cos(\sqrt z\,D_1)$ after averaging, with $D_1$ their diagonal difference. Its derivative in $z$ is between $-D_1^2/2$ and zero since $|D_1|\le2h$. The mean of $D_1^2/2$ equals $c_*$ by the simplex variance and fixed diagonal sum. This proves \eqref{eq:pairder}.

From \eqref{eq:cond} and $0\le u^2/2-1+\cos u\le u^4/24$,
\[
 0\le \Re G_i-U_i+z_i w/2
 \le \tfrac12 z_i h^4\{e(M-2z_i)/d+z_i F/12\}.
\]
As $w\ge (d-1)c_*/d$ by conditioning on the deletion, both $c_*-w/2$ and $w/2$ are at most $h^2 b_d/(2d(d-1))$. Thus $U_i-z_iw/2$ is Lipschitz in $z_i$ with this constant. Apply the variance identity using two independent grid indices and $\Var_\pi z_i=1/8$. The standard deviation of the error is at most half its range. This gives $\mathrm{sd}_\pi(\Re G_i)\le h^2 R$. Finally $U_i\ge1-c_*(M-2z_i)/2$ and $\E_\pi z_i=1/2$ give the claimed mean.

\emph{Imaginary variation.}
The imaginary part in \eqref{eq:cond} is $-T_i\E C W_i\sinc(T_i C)$. Since $\E C=0$, the modulus divided by $|T_i|$ is at most $\sqrt w$ times the standard deviation of $W_i\sinc(T_i C)$. Both factors have absolute value at most one. By the two-copy variance identity the standard deviation of their product is at most the sum of their standard deviations. Use the range estimate for the first and $|1-\sinc u|\le u^2/6$ with \eqref{eq:row4} for the second. This gives $\E_\pi(\Im G_i)^2\le h^4 I_0^2$, including the zero node by symmetry.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:price} for $k\ge4$]
Here are details of the constants. Write $t=h^2$, $N=kn/(2t(D+\sqrt{D^2-n}))$, and replace $D$ in this upper estimate by $1-V/(4d)$. By Lemmas~\ref{lem:dual} and \ref{lem:disp} we need to bound
\[
                \mathcal B(t)=N^2+(kR/L)^2+(k I_0/L)^2 .
\]
Hold the normalized frequencies and the deletion probabilities fixed in this numerical bound. The function is convex on $0\le t\le0.618$. Indeed $n/t,V/t$ are constant and $D^2-n$ in the estimate is the square of a decreasing affine function minus a nonnegative multiple of $t$. Its positive square root is concave by differentiation. The remaining terms have nonnegative power series. All denominators are positive as seen below. Also
\begin{equation}\label{eq:tanbound}
 9\log(1+\tan^4(h/2))/h^4\ \ge\ (9/16)(1+t/3).
\end{equation}
To see this put $u=h/2$, $y=\tan^4 u$. Use $\log(1+y)\ge2y/(2+y)$ and $\tan u\ge u(1+u^2/3+2u^4/15)$ by integrating $1+\tan^2 u$ successively. The fourth power of the parenthesis is at least $1+4u^2/3+6u^4/5$, which dominates $(1+4u^2/3)/(1-u^4(1+4u^2/3)/2)$ for $u^2\le0.155$.

For clarity the following are upward bounds at $t=0.618$.
\[
\begin{array}{c|ccc}
 k& N&kR/L&k I_0/L\\ \hline
 4&.524&.471&.394\\
 5&.440&.437&.343\\
 6&.385&.379&.349\\
 7,8&.353&.365&.346\\
 9\text{--}16&.423&.365&.500\\
 \ge17&.360&.305&.492
\end{array}
\]
We give the arithmetic rules to reproduce the bounds. At $4\le k\le8$ maximize $N$ over corners. Its sublevel condition $N\le u$ is equivalent, when $2tu/k\le D$, to
\[
                n/t\le 4uD/k-4tu^2/k^2 .
\]
The left side is convex in the original frequencies, the right side concave. It suffices to put $V/t=4r(k-r)/k$ and $a^2/t=4(k-r)^2/(k^2d^2)$ for $1\le r\le k/2$, by the largest possible centered deletion mean at a corner. For $R$ take the maximum of the indicated quadratic on the unit interval by testing the vertex and endpoints. For $I_0$ use the moments of $z_i$ of orders one through three, namely $1/2,3/8,5/16$, with $11/32$ in place of $5/16$ for $k=4$, from the cosine sum.

For $k\ge9$ use $V/t\le k$, $n/t\le1/(k+1)+4/k^2$ and
\[
 \begin{split}
 L&\ge1-\tfrac t2\left(\frac{d^2}{2(d^2-1)}+\frac1{2d}\right),\\
 kR&\le \frac{k}{m\sqrt{32}}+
       \frac{tk}{4d}\left(\frac{mM}{2(m^2-1)}+\frac5{12d}\right),\\
 k I_0&\le \sqrt{\frac{t}{2d}}\,k
 \left(\frac{M}{2}\min\left(\frac{m}{2(m^2-1)},\frac8{m(m+1)}\right)
      +\frac{\sqrt5}{6d}\right).
 \end{split}
\]
Substitute $9,\ldots,16$ in these expressions. For $k\ge17$ use the second term of the minimum. Each upper bound then decreases, and the lower bound on $L$ increases, as follows by writing each ratio as a product of decreasing positive factors. In particular $kM/(\sqrt d\,m(m+1))$ decreases. The sums of the three squared entries in every row are below $(9/16)(1+0.618/3)$. At $t=0$ we have $N\le(1+4/k)/4$, $kR\le k/(m\sqrt{32})$, $I_0=0$, giving a sum at most $3/8$. Convexity and \eqref{eq:tanbound} prove \eqref{eq:sharpprice}.

Finally $\log(1+\tan^4 u)/u^4$ increases for $0<u\le\pi/8$. Differentiation reduces this to $2u/\sin(2u)\ge(1+y)\log(1+y)/y$. The right side is at most $1+y/2$ by differentiation, and the left side is at least $1+(2/3-2u^2/15)u^2$ by the sine series. Use $\tan u\le u/\cos(\pi/8)$. This proves both constant assertions by the three-column equality and the zero loss at $k=2$.
\end{proof}

\section{The large-order constant and a variance correction to the grid}

The extremal finite constant is attained at three columns. At high orders there is a different constant. It can be recovered by moving the nodes with just one summary of the spectrum, without changing any weights. In this section $V=\sum_l(x_l-\bar x)^2$ counts every occurrence in the full list.

\begin{thm}[Uniform large-order efficiency and corrected nodes]\label{th:large}
Uniformly over the whole interval $0<h\le\pi/4$ and all allowed configurations, as $k\to\infty$,
\begin{equation}\label{eq:large}
 \log\frac{\lambda_*}{\lambda_{\rm Ch}}
     =\frac{V^2}{16 k^4}+O(h^4 k^{-5/2}).
\end{equation}
The design with the unchanged Chebyshev weights and nodes
\begin{equation}\label{eq:correctnodes}
        T_i'=T_i+\frac{V}{2k^3}(T_i^3-T_i)
\end{equation}
attains this same expansion in place of $\lambda_*$. Its log efficiency loss relative to the optimum is $O(h^4 k^{-5/2})$. In particular the supremum of $k^2 h^{-4}\log(\lambda_*/\lambda_{\rm Ch})$ tends to $1/16$, uniformly for $0<h\le\pi/4$.
\end{thm}
\begin{proof}
We give the uniform estimates explicitly since a fixed-order expansion does not allow this limit. Assume again that the frequencies have been centered. Below, a bounded number of deletions or replacements means at most a fixed absolute number, say eight. Constants may depend on this number only. Write $\alpha=V/(2k^2)\le h^2/(2k)$. Allow the base time grid $t$ to be anywhere along the segment from $T$ to $T'$. It is symmetric and stays in the interval since the cubic perturbation is increasing after addition to the identity. Write $D_t=I(t,x)$, which is bounded below by an absolute positive constant.

\emph{Comparison after a bounded number of changes.}
If $u,y$ are obtained from $t,x$ by a bounded number of deletions and replacements, with $r=k-O(1)$ entries in each, times in the interval and replacement frequencies in the original centered range, then
\begin{align}
 I(u,y)&=D_t+O(h/\sqrt{k}),\label{eq:dim}\\
 \partial_{u_l} I(u,y)&=i\bar y I(u,y)-2\alpha u_l D_t+O(h^2 k^{-3/2}).\label{eq:dimder}
\end{align}
To verify the first estimate condition the full Haar integral on the rows whose times are removed. Each removed diagonal value has expected absolute value $O(h/\sqrt k)$ by the simplex variance. Dropping their phase costs this much. On the remaining rows the conditional integral is an orbital integral for the compressed frequencies, by invariance under unitaries on the remaining rows. By interlacing their sorted list has $\ell_1$ distance $O(h)$ from the desired list, since the sum of the widths of the interlacing intervals is bounded by the range times the codimension. Replacements cost the same order of distance. In these comparisons the time sum is $O(1)$ and the frequency sum $O(h)$. Formula \eqref{eq:ibp} bounds each frequency derivative by $O(1/k)$ and each time derivative by $O(h/k)$. These bounds also hold along the comparing segments. This proves \eqref{eq:dim}, and the argument works for every interlacing compression of bounded codimension.

For $B=Q\diag(y)Q^*$, each diagonal or off-diagonal entry has fourth absolute moment $O(h^4/k^2)$. For a diagonal entry this follows by the simplex moment expansion in \eqref{eq:row4} without deletion, after centering at $\bar y$. For an off-diagonal entry use polarization on the four unit vectors $(e_l\pm e_j)/\sqrt2,(e_l\pm i e_j)/\sqrt2$. Conditioning now on rows $l,j$ gives, for $l\ne j$,
\begin{equation}\label{eq:weighted}
 \E |B_{lj}|^2 e^{iH}
   =D_t\,\E |B_{lj}|^2+O(h^3 k^{-3/2}).
\end{equation}
Indeed the conditional integral from the other rows differs from $D_t$ by $O(h/\sqrt k)$ uniformly by the preceding argument. Dropping the two phases against the weight costs $O(h^3 k^{-3/2})$ by Cauchy--Schwarz and the fourth moment. The identical estimate holds for the weight $(B_{ll}-a)^2$ when $|a|\le 2h/k$, with just row $l$ conditioned. Since $\E |B_{lj}|^2=V(y)/(r^2-1)=V/k^2+O(h^2/k^2)$ and $\bar u=O(1/k)$, substitution in \eqref{eq:ibp} proves \eqref{eq:dimder}.

\emph{The two losses at the Chebyshev grid.}
Take any probability vector $\rho$ on the target indices and form $g_i,G_i,a$ as in Lemma~\ref{lem:dual}. At the grid $T$ we have uniformly
\begin{equation}\label{eq:gshift}
 G_i-G_l=\alpha D(T_i^2-T_l^2)+O(h^2 k^{-3/2}).
\end{equation}
Indeed fix all times except the two in question. Pass from deletion of $T_l$ to deletion of $T_i$ by integrating in the one free slot from $T_i$ to $T_l$. For the term indexed by $j$ multiply the integral at the moving slot $s$ by $e^{ia(T_i+T_l-s)}$. In its derivative \eqref{eq:dimder} the mean term becomes $i(\mu_j-a)$ times the phased integral. Its weighted sum is $O(h^2 k^{-3/2})$ by \eqref{eq:dim}, because $\sum\rho_j(\mu_j-a)=0$. Integrating the other leading term $-2\alpha sD$ proves \eqref{eq:gshift}. Since $\E G_i=D+O(h/\sqrt{k})$, we obtain
\[
 \frac{\Var G_i}{(\E G_i)^2}=\alpha^2/8+O(h^4 k^{-5/2}),\qquad
 \frac{|g_i|^2}{\E_\pi |g_i|^2}
   =1+2\alpha(z_i-1/2)+O(h^2 k^{-3/2}).
\]
We use the demodulated interpolation proof of Lemma~\ref{lem:dual} once more. By \eqref{eq:weighted} the second derivative in $u$ of $e^{-ia(u-T_i)}\phi_i(u)$ equals $-2\alpha D+O(h^2 k^{-3/2})$, uniformly on the interval. Thus $B'(u)=-\alpha+O(h^2 k^{-3/2})$ and $\Re B(0)=0$. The maximum of $u^2(1-u^2)$ is larger than its grid average. To recover the average in the upper bound, interpolate instead the values
\[
  \mathrm{sign}(p_i)e^{iaT_i}(1-\beta(T_i)),\qquad
                 \beta(u)=\tfrac12\alpha^2 u^2(1-u^2).
\]
After demodulation the new function is
\[
 (1-\beta(u))\cos(d\theta)-\sin\theta\sin(d\theta)\widetilde B(u),
 \qquad \widetilde B=B+O(\alpha^2).
\]
Indeed in the divided difference defining $B$ multiply the numerator's two terms by $1-\beta(T_i)$ and $1-\beta(u)$ respectively. The change is bounded by $\|\beta\|_\infty |B|+O(\|\beta'\|_\infty/D)$ by splitting off the common factor at $u$. In the real two-by-two estimate the first squared diagonal is now $1-\alpha^2u^2(1-u^2)+O(\alpha^4)$ and the second is $O(h^2/k)$. The squared cross entry divided by the diagonal gap is at most $\alpha^2u^2(1-u^2)+O(h^4 k^{-5/2})$. Thus the squared sup norm is at most $1+O(h^4 k^{-5/2})$. The coefficient test in Lemma~\ref{lem:dual} uses $\E_\pi[(1-\beta(T_i))G_i]$ in place of $\E G_i$. The ratio of the new test to the old one is $1-\alpha^2/16+O(h^4 k^{-5/2})$ by \eqref{eq:gshift} and $\E z_i(1-z_i)=1/8$. The resulting upper bound on log loss is
\[
                    \alpha^2/8+2\alpha^2/16+O(h^4 k^{-5/2}).
\]

\emph{Attainment by the perturbed grid.}
For a symmetric grid $t$ on the segment define $g_i(t)=\sum_j\rho_j I(t_{\widehat i},x_{\widehat j})$ with $\rho$ fixed. Along the segment,
\begin{equation}\label{eq:cancelmove}
 \frac{|g_i(T')|^2}{D_{T'}^2}
   =\frac{|g_i(T)|^2}{D^2}+O(h^4 k^{-5/2}).
\end{equation}
Indeed for a slot $l\ne i$ the logarithmic derivatives of the moduli of $g_i(t)$ and the full integral both equal $-2\alpha t_l+O(h^2 k^{-3/2})$ by \eqref{eq:dimder}. For the deleted sum its mean term divided by $g_i(t)$ is $ia+O(h^2 k^{-3/2})$ by \eqref{eq:dim}, so its leading part is imaginary. All denominators are bounded below for large $k$. At the omitted slot the difference is $O(h^2/k)$. Integrate, using $\max|T_l'-T_l|\le\alpha/k$.

Write $\kappa=\alpha/k$, $r_i=|p_i(T')/p_i(T)|$. Uniformly,
\begin{equation}\label{eq:ratios}
 r_i=1-\alpha(z_i-1/2)+O(h^2/k^2),\qquad
              \E_\pi(r_i-1)=\alpha^2/16+O(h^4/k^3).
\end{equation}
For the first equality use the product of the inverses of $1+\kappa(T_i^2+T_iT_l+T_l^2-1)$ for $l\ne i$. The coefficients of $\kappa$ in the factors before inversion sum to $(k-3)(z_i-1/2)$. For the second interpolate the Chebyshev polynomial of degree $d$ at the new nodes and compare leading coefficients. This gives
\[
 \sum_i\pi_i r_i\cos\big(d(\arccos T_i'-\arccos T_i)\big)=1.
\]
The angle change is $\kappa T_i\sqrt{1-T_i^2}+O(\kappa^2\sqrt{1-T_i^2})$, uniformly including the endpoints. This follows by integration along the segment, since the squared sine changes there by a relative $O(\kappa)$ away from the fixed endpoints. Taylor expansion and $\E z_i(1-z_i)=1/8$ give \eqref{eq:ratios}.

For any nonnegative unit vector $q$, take $\rho$ proportional to $q_jv_j$ as before. The ratio of the inverse Rayleigh quotients on $q$ at $T'$ and $T$, both with weights $\pi$, equals, by \eqref{eq:invgrid} and \eqref{eq:cancelmove},
\[
 \frac{\E_\pi r_i^2 |g_i(T)|^2}{\E_\pi |g_i(T)|^2}+O(h^4 k^{-5/2})
 =1+\frac{2\alpha^2}{16}+\frac{\alpha^2}{8}
       -\frac{4\alpha^2}{8}+O(h^4 k^{-5/2}).
\]
The terms on the right come from twice the mean, the square, and the cross term of $r_i-1$ using \eqref{eq:ratios} and \eqref{eq:gshift}. In particular the error in the normalized squared modulus is multiplied by $r_i^2-1$. Both inverse norms are attained on nonnegative vectors by Lemma~\ref{lem:sector}. Maximizing therefore proves the matching lower estimate for the gain. Finally $V\le kh^2$, with $V=b_k h^2$ attained by a nearly equal split of the full list at $\pm h$, for example by taking one highest derivative as target and all other occurrences as nuisance. This proves the supremum assertion.
\end{proof}

\section{The fourth-order coefficient at prescribed order}

The uniform bound does not require solving for a stationary grid. At fixed order a local calculation determines which frequencies are worst, even when the target weights are free to vary. In this calculation $x$ is the centered frequency list in physical angular units. Let $q_j=v_j^2/\sum_l v_l^2$ with the unnormalized cofactor weights in \eqref{eq:invgrid}. Put $m_1=\sum q_j x_j$, $m_2=\sum q_j x_j^2$, using the target occurrences in those sums, and $V=\sum_l x_l^2$ on the full list. For $d=k-1\ge2$ set
\[
 B=\frac{V-2m_2}{d(d-1)}+\frac{m_1^2}{d^2},\qquad
 C=\frac{V}{k(k+1)}+\frac{m_1^2}{d^2}.
\]
\begin{thm}[Fourth-order loss and extremal frequency lists]\label{th:fourth}
At fixed $k\ge3$,
\[
 \log\frac{\lambda_*}{\lambda_{\rm Ch}}=
 \begin{cases}
 B^2/16+O_k(h^6),& k=3,\\
 (B^2+C^2)/32+O_k(h^6),& k\ge4 .
 \end{cases}
\]
The remainders are uniform in all normalized data. The optimal nodes satisfy
\[
        t_i=T_i+\frac{C}{2d}(T_i^3-T_i)+O_k(h^4).
\]
The worst fourth-order coefficient over all configurations at that order is attained with one target and all frequencies at the two band edges. More explicitly for $k\ge4$ it is the maximum of $(B_r^2+C_r^2)/32$ for $1\le r\le k$, where
\[
 B_r=\frac{4(r-1)(k-r)}{d^2(d-1)},\qquad
 C_r=\frac{4r(k-r)}{k^2(k+1)}+\frac{4(k-r)^2}{k^2 d^2}.
\]
These are coefficients of $h^4$. For $k=3$ the maximum is $1/16$.
\end{thm}
\begin{proof}
In a symmetric grid $z$ use coordinates $S=\sum|p_i(z)|$, $\pi_i'=|p_i(z)|/S$ and $w_i=\pi_i'(1+u_i)$, with $\sum\pi_i'u_i=0$. Let $P_0=\sum p_i(z)^2/w_i$, $l_i=(p_i(z)^2/w_i)/P_0$. At $T,u=0$ write $\delta_i=z_i-T_i$. After removing the common cofactor prefactor, the logarithm of the largest inverse eigenvalue has expansion
\begin{equation}\label{eq:logjet}
 \log P_0+(a_0-b_0)\sum_i z_i^2+B\sum_i l_i z_i^2+O_k(h^4),
\end{equation}
where $a_0=V/(k^2-1)$ and $b_0=(V-k m_2/d)/(d^2-1)$. To verify it, the full squared determinant factor contributes $a_0\sum z_i^2$. In the deleted determinant the centered angle variance is
\[
 \frac{(V-k x_j^2/d)(\sum z_i^2-k z_i^2/d)}{d^2-1}
\]
and the mean angle is $z_i x_j/d$. The linear imaginary part cancels in the symmetric sum of outer products. At zero the normalized inverse is rank one with unit top eigenvector $(\sqrt{q_j})$. Testing its quadratic correction on this vector adds the negative average variance and subtracts $(m_2-m_1^2)\sum l_i z_i^2/d^2$ from the mean phases. Thus the last coefficient is $kb_0/d-(m_2-m_1^2)/d^2=B$. The compact normalization of Theorem~\ref{th:sat} justifies the expansion also with two grid derivatives. Equivalently, after removing the common factor, \eqref{eq:invgrid} is analytic at zero for arbitrary unit cofactor vectors held fixed. Symmetric sums are even under simultaneous reversal of frequency signs. This argument allows the vector to be chosen afresh for each bandwidth.

By interpolation of the Chebyshev polynomial, as in \eqref{eq:ratios}, the quadratic part of $\log P_0$ about its minimum is
\[
    d^2\sum_{0<i<d}\pi_i\frac{\delta_i^2}{1-T_i^2}
           +\sum_i\pi_i u_i^2.
\]
Indeed $P_0=S^2\sum\pi_i'/(1+u_i)$ and the first variation of $S$ vanishes. The first variation of $\sum l_i z_i^2$ is
$\sum_i T_i\delta_i-\sum_i\pi_i T_i^2 u_i$. For the position part, differentiate $\log |p_i|$ to get $-\sum_{j\ne i}(\delta_i-\delta_j)/(T_i-T_j)$. In its coefficient at $\delta_l$ subtract $T_l^2$ from the test values using stationarity of $S$, leaving $\sum_{i\ne l}\pi_i(T_i+T_l)=(1-2\pi_l)T_l$ in addition to the direct $2\pi_l T_l$. As $2(a_0-b_0)+B=C$, minimizing the resulting quadratic and linear terms gives the asserted node motion and $u_i=B(T_i^2-1/2)/2+O_k(h^4)$. The implicit function theorem gives displacements $O_k(h^2)$, so all dropped terms in the gain, including the variation of the remainder of \eqref{eq:logjet}, are $O_k(h^6)$. Completing the squares gives gain
\[
 \tfrac14\left(C^2\E_\pi T_i^2(1-T_i^2)+B^2\Var_\pi T_i^2\right)+O_k(h^6).
\]
The cosine sums give the claimed two cases.

For a single target $j$, $B$ becomes $V(x_{\widehat j})/[d(d-1)]$ and $C$ becomes $V/[k(k+1)]+x_j^2/d^2$. In general $C$ is bounded by the average of these single-target quantities. The same holds for $B$ when nonnegative. Thus for $B\ge0$ convexity of the squared norm bounds the gain by the best single target. For a single target both entries are nonnegative convex functions of the original frequency list, so the maximum is attained at a corner. Taking $r$ occurrences at the target edge gives the two displayed numbers, with one highest derivative as target.

If $B<0$, scale $h$ to one in its quadratic coefficients. Then $-B\le(m_2-m_1^2)/d^2\le1/d^2$ by the range bound, settling $k=3$. For $k=4$ use $C\le\max C_r=2/5$, so $B^2+C^2\le1/81+4/25<B_2^2+C_2^2$. For $k\ge5$, allowing real $r$ in the quadratic $C_r$ gives
\[
 dC\le\frac{(k-1)^3}{k(k+1)(k-3)}\le 11/10 .
\]
But splitting the $d$ nuisance occurrences as evenly as possible gives $dB_r\ge1$ and $d C_r\ge d(k-4/k)/(k(k+1))\ge0.56$. Thus $1/d^2+(11/10)^2<1+0.56^2$ bounds the comparison after multiplication by $d^2$. This proves the extremal formula.
\end{proof}

\section{Stability of the sampling law}
Small loss in the criterion and small changes in the design are different statements. The next comparison controls the positions and masses themselves.

\begin{thm}[Stability of the optimal law]\label{th:eff}
Let $k\ge2$ and $0<h\le\pi/4$. Order both grids in the same direction. For the weights and positions of Theorem~\ref{th:threshold},
\begin{equation}\label{eq:motion}
 \sum_i\pi_i\log\frac{\pi_i}{w_i}
 +\frac{k}{8}\sum_i\pi_i(t_i-T_i)^2\le\frac{18000 h^4}{k}.
\end{equation}
The weighted root mean square displacement is at most $380h^2/k$, and $\sum|w_i-\pi_i|\le190h^2/\sqrt{k}$. If $0<h\le1/100$, all pairwise spacings satisfy
\[
 \left|\frac{t_i-t_j}{T_i-T_j}-1\right|\le210 h^2\qquad(i\ne j).
\]
\end{thm}
\begin{proof}
The result for two columns follows from the endpoint formula. For $k\ge3$ let $q$ be the positive unit eigenvector of the inverse at $T,\pi$, and retain the probabilities $\rho$ defined from $q$ in the proof of Theorem~\ref{th:price}. Write
\[
 c_i(z)=\frac{|\sum_j\rho_j I(z_{\widehat i},x_{\widehat j})|}{|I(z,x)|},
 \qquad M(z,w)=\frac{1}{(d!\sum q_jv_j)^2\lambda_{s-1}(z,w)}.
\]
By \eqref{eq:invgrid}, $M(z,w)\ge\sum_i p_i(z)^2c_i(z)^2/w_i$, with equality at the Chebyshev law.

\emph{Control of the cofactor factors.}
Consider both a segment between symmetric grids and the comparison of two deleted lists at $T$ by varying just the differing time argument. In the deleted list the absolute time sum is at most one. The mean angle is bounded by $2h/k$, and the variance by $9h^2/8$ for $d\ge3$ and $4h^2/3$ for $d=2$. For $d=2$ on the segment between grids there is no motion, and in a deleted-list comparison at $k=3$ use the real positive centered sinc formula. In particular for all $d\ge3$ each deleted integral has real part at least $1-(9/16+2/k^2)h^2>1/2$. For $d=2$, a frequency difference at most $2h$ and time difference at most two give real part at least $\sinc(2h)\cos(2h/3)>1/2$. In every case the imaginary part is bounded by $1.12h$ by separating the mean from the centered integral (real at $d=2$).

Consequently the numerator inside the modulus has real part at least $1/2$ and sine of its argument bounded by $2.24h$. By \eqref{eq:ibp} a coordinate derivative of each deleted integral differs from its imaginary mean-frequency multiple by at most $2h^2/d$, using $V(x_{\widehat j})\le d h^2$. The absolute mean frequency is at most $2h/d$. Projecting the derivative onto the direction of the averaged integral therefore bounds the log modulus derivative by $2(2+2(1.12+2.24))h^2/d\le18h^2/d$. The full term contributes at most $3h^2/k$ by the same argument and the full variance bound for $k\ge3$. If $D^2=\sum_i\pi_i(t_i-T_i)^2$, then $\sum|t_i-T_i|\le\sqrt2 k D$. It follows that
\[
 \max_i|\log c_i(t)^2-\log c_i(T)^2|\le90h^2D,\qquad
 \mathrm{range}_i\,\log c_i(T)^2\le72h^2/d .
\]
For the second estimate the full denominator is common.

\emph{Curvature from the grid.}
Let $W=2^{d-1}$, so $|p_i(T)|=W\pi_i$. Put $r_{ij}=(t_i-t_j)/(T_i-T_j)>0$, $g(r)=r-1-\log r$, and
\[
 L=\sum_i\pi_i\log\frac{|p_i(t)|}{|p_i(T)|}
   =\sum_i\pi_i\sum_{j\ne i}g(r_{ij}).
\]
Indeed the linear terms vanish since $\sum|p_i(z)|$ has a minimum at $T$ for fixed endpoints, by interpolation of the Chebyshev polynomial. The second derivative of minus log distance on $(0,2]$ is at least $1/4$. With $\delta_i=t_i-T_i$ and $\sum_i\delta_i=0$ by symmetry, this gives
\[
 L\ge\tfrac18\sum_i\pi_i\sum_j(\delta_i-\delta_j)^2\ge kD^2/8.
\]

Test the inverse at $(t,w)$ on $q$ and apply Jensen's inequality to the logarithm with weights $\pi$. At $T$ the value on $q$ is the maximum, and $M(T,\pi)=W^2\sum_i\pi_i c_i(T)^2$. The difference between the log mean and the mean log of $c_i(T)^2$ is at most $(72h^2/d)^2/8$ by the bounded-variable exponential inequality. Consequently
\begin{align*}
 0\ge\log\frac{M(t,w)}{M(T,\pi)}
 &\ge 2L+\sum_i\pi_i\log(\pi_i/w_i)-90h^2D-648h^4/d^2\\
 &\ge L+\sum_i\pi_i\log(\pi_i/w_i)-18000 h^4/k.
\end{align*}
In the last step use $kD^2/8-90h^2D\ge-16200 h^4/k$ and $k/d^2\le2$. This proves \eqref{eq:motion}. Apply Pinsker's inequality for the weights. Finally, for $h\le1/100$, $(\pi_i+\pi_j)g(r_{ij})\le L$ gives $g(r_{ij})\le18000 h^4\le0.00018$. This forces $0.9<r_{ij}<1.1$, on which $g(r)\ge(r-1)^2/(2\cdot1.1^2)$. The pairwise bound follows.
\end{proof}

\subsection{Two three-column experiments}
The optimal weights in the profiled example of Proposition~\ref{pr:sharp} are the degree-one intercept case ($m=1$, $\ell=0$) of Dette and Melas \cite[Theorem 3.1, (3.1)--(3.6)]{DM03}.

\begin{prop}[Sharp power of the grid loss and end of uniqueness]\label{pr:sharp}
With nuisance frequencies $-h,h$ and a single unit target at zero, $0<h<\pi/2$, the unique optimum has weights proportional to $(1/2,\cos h,1/2)$ at $-1,0,1$. In this example
\[
 \lambda_*=\tan^4(h/2),\qquad
 1-\lambda_0(\mu_*)/\lambda_*=
 \frac{(1-\cos h)^2}{2(1+\cos^2 h)}\sim h^4/16 .
\]
Thus the fourth power in Theorem~\ref{th:price} cannot be increased. For $h\ge\pi/2$ the optimal information in this example is one. For two unprofiled unit targets $-h,h$, uniqueness already fails at every $h>\pi/4$.
\end{prop}
\begin{proof}
Put $c=\cos h>0$ in the first range. The residual $1-2\cos(ht)/(1+c)$ has uniform norm $(1-c)/(1+c)$ attained only at the three indicated points. It is orthogonal to both nuisance columns for the displayed weights. This gives the optimum by testing that residual on any law. Equality requires the three contacts as the only possible support, and orthogonality to sine forces equal endpoint masses. Orthogonality to cosine then fixes their sum. For the Chebyshev weights, projection on cosine gives $(1-c)^2/(2(1+c^2))$ for the information. For $h\ge\pi/2$ use equal masses at $\pm\pi/(2h)$, making the target orthogonal to the nuisance space.

For two unprofiled targets the minimum eigenvalue is $1-|\int e^{2iht}\,d\mu|$. When $h>\pi/4$ take equal masses on any two points at distance $\pi/(2h)$ in the interval. All such translations give information one. When $0<h\le\pi/4$, the real part of the integral is at least $\cos(2h)$ and equality in the modulus bound forces the two endpoints with equal masses.
\end{proof}

For comparison take all three columns at $-h,0,h$ as unprofiled unit targets. This example has a classical solution in the orthonormally transformed basis $1,\sqrt2\cos(ht),\sqrt2\sin(ht)$. Melas \cite[Section 4.3.3, Proposition 4.3.1, (4.76)--(4.77)]{Mel} gives the same endpoint weight. His basis differs by a common scale of $1/\sqrt2$, leaving the design unchanged. Wu \cite[Theorem 1(c)]{Wu} treats the first-order partial cycle in the basis $1,\cos(ht),\sin(ht)$. Rescaling those two regressors changes the coefficient unit sphere.

For $0<h\le\pi/2$ put $c=\cos h$, $D_1=2+(1+c)^2$. The total endpoint weight is $p=(2+c)/D_1=1/2+h^2/12+O(h^4)$, equally divided, and the remaining mass is at zero. The unit vector $(1,-(1+c),1)/\sqrt{D_1}$ has response of modulus bounded by $(1-c)/\sqrt{D_1}$. On this design multiplication by the Gram gives the same vector times $(1-c)^2/D_1$, using $pD_1=2+c$. The other even eigenvalue is at least one by testing the central column, and the odd eigenvalue is $2p(1-c^2)\ge(1-c)^2$. This proves the stated weight is optimal and illustrates the difference made by profiling.
 
\section{Moving jets and simultaneous degenerations}
The preceding identities retain the full moving response. For comparison, consider fixed finite order and a Hilbert-space Jacobian $M=(F+O(h))D$, $D_{jj}=h^j/j!$, $j=0,\dots,p-1$. Let $P$ project off the nuisance space and suppose $K=F^*PF>0$. Then
\[
 \lambda_j(M^*PM)=\frac{h^{2j}}{(j!)^2}
 \frac{\det K_{[j+1]}}{\det K_{[j]}}(1+O(h)),
\]
where $[j]$ denotes the first $j$ columns and rows. Indeed the middle Gram matrix lies between $(1\pm Ch)K$ in Loewner order. For $DKD$ the first principal minor of each size is the unique lowest power. Comparison with $D^2$ orders the eigenvalues and shows that each successive ratio is $O(h^2)$, so each elementary sum equals the corresponding top product to relative $1+O(h^2)$. Taking ratios proves the claim. The earlier components of the $j$th unit eigenvector are $O(h^{j-i})$ for $i<j$ by the lower form bound, and descending induction from the last vector gives convergence up to phase to the coordinate axes.

A fixed range assumption would invalidate this argument for some response curves. For $\phi_x=e_1+xe_2+x^2e_3$, differentiation of $m_0\phi_{hm_1/m_0}$ at $(1,1)$ gives $e_1-h^2e_3$ and $he_2+2h^2e_3$. Both leave the limiting jet plane. This is the moving-column repair of \cite{dec}.

\begin{prop}[Tied orders after profiling]\label{pr:ties}
Let $A,B$ be finite moving nuisance and target matrices, with $A$ of full column rank. Set $L_j=\sum_{|J|=j}\det([A,B_J]^*[A,B_J])$ including $L_0$. Suppose $L_j\sim c_j h^{u_j}$ with $c_j>0$ through the profiled rank. Then $u_j-u_{j-1}$ are nondecreasing. For a maximal run of equal differences $\alpha$ at $j=i+1,\dots,i+t$, the corresponding eigenvalues divided by $h^\alpha$ converge in decreasing order to the roots of
\[
 \sum_{v=0}^t(-1)^v(c_{i+v}/c_i)z^{t-v}.
\]
\end{prop}
\begin{proof}
Schur complementation gives $e_j=L_j/L_0$. Each $e_j$ lies between the product of the top $j$ values and a fixed binomial multiple. Taking ratios first gives the individual orders and their monotonicity. In $e_{i+v}$ every leading product uses all earlier groups and $v$ members of this group. Divide by $e_i h^{v\alpha}$ and pass to any subsequential limit. Its elementary sums are the stated coefficients, determining the whole ordered list.
\end{proof}
Cauchy--Binet computes the $L_j$ by positive sums of squared minors, as in \cite{joint}. This rule handles a singular limiting metric whenever the first nonzero minor coefficients are available. In the Fourier case \eqref{eq:nu} bypasses their enumeration and Theorem~\ref{th:spectrum} also allows increasing order.

\end{document}